\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in,top=1.02in,bottom=1.02in,headheight=15pt,headsep=20pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{164A59}
\definecolor{muted}{HTML}{4E6067}
\usepackage{titlesec}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Memory Threshold for Query-Optimal First-Order Convex Minimization},
 pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Oracle complexity and persistent memory}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{0.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{0.62em}{}
\titlespacing*{\section}{0pt}{3.0ex plus .7ex minus .5ex}{1.45ex}
\titlespacing*{\subsection}{0pt}{2.45ex plus .6ex minus .4ex}{.85ex}
\setlist{leftmargin=1.8em,itemsep=.25em,topsep=.45em,parsep=0pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\numberwithin{equation}{section}
\renewcommand{\theequation}{\Roman{equation}}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\epsD}{\varepsilon_D}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\mathrm d}
\newcommand{\sect}[1]{\S\ref{#1}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\route}[2]{\noindent\hyperref[#1]{\textbf{\ref*{#1}}\enspace #2}\dotfill\pageref{#1}\par}

\title{The Memory Threshold for Query-Optimal First-Order Convex Minimization}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 24, 2026; expanded December 25, 2026}

\begin{document}
\makeatletter
\let\fulltitle\@title
\def\@title{\parbox{.715\linewidth}{\centering\fulltitle}}
\makeatother
\maketitle
\begin{abstract}
For $S=\log_2(1/(\eps\sqrt D))\to\infty$, the minimum persistent
memory for convex minimization to error $\eps$ in $O(DS)$ first-order
queries is $\Theta(D^2S)$ bits, even with unrestricted randomness.
The query count is optimal up to a constant factor. We consider globally $1$-Lipschitz convex functions on
Euclidean $\RR^D$ with a minimizer of norm below $1/2$. Each call returns
the exact value and one subgradient. The query cap is worst-case, success
probability is at least $2/3$ per input, and temporary computation is free.
Below a sufficiently small constant fraction of $D^2S$ bits we prove a
query penalty of order at least
$\min\{(D/\log D)^{1/4},2^{13S/24}\}$.
A deterministic cutting-plane method attains the threshold by controlling
rounding errors jointly across cuts. At $\eps=1/(\sqrt D\log D)$
the threshold is $\Theta(D^2\log\log D)$ bits.
For deterministic algorithms with $m$ bits and
$(2+\nu)\log_2D\le L=\log_2(1/\eps)\le100D$, $\nu>0$ fixed, we also obtain
\[
 Q=\Omega_\nu\!\left(DL+\frac{D^3L^2}{m+D(L+\log^2D)}\right).
\]
The hard instances confine useful queries to the vicinity of the
graph of a linear map. By replaying several continuations from one
state with some rows of the map omitted, we bound how many independent
matrix products the state can recover.
\end{abstract}

\section*{What must an optimizer remember?}
One exact subgradient can give an optimizer an entire row of a matrix.
A cutting-plane method might keep that row for hundreds of calls.
An algorithm with limited memory can revisit the query, store some
projections of the row, or encode information about many rows together.
How many bits must remain available if the algorithm is to finish
within a constant factor of the best possible query count?

The distinction between two precision scales matters here. At
$\eps=1/(\sqrt D\log D)$ the usual bit count from storing individually
accurate cuts is of order $D^2\log D$. We show that
$\Theta(D^2\log\log D)$ bits suffice and are necessary, even if a
randomized method may err on each input with probability $1/3$.
At $\eps=e^{-D}$ the answer grows to $\Theta(D^3)$ bits.
In both cases the ratio of optimal state size to optimal query
count is of order $D$.

\clearpage
\pdfbookmark[1]{Model and principal results}{results}
\section*{Model and principal results}
Let
\[
 \ell=\lceil\log_2D\rceil,\qquad L=\log_2(1/\eps),\qquad
 Z=\frac1{\eps\sqrt D},\qquad S=\log_2 Z=L-\tfrac12\log_2D .
\]
We consider large $D$. A call at $x\in\RR^D$ returns the exact value
$F(x)$ and one $g\in\partial F(x)$. The function is globally convex
and $1$-Lipschitz in Euclidean norm. Some global minimizer $x_*$
has $\|x_*\|<1/2$. We require $F(\widehat x)-F(x_*)\le\eps$.
All bounds also hold if queries and output are confined to the closed
unit ball. Lower bounds use a fixed choice at ties. Upper bounds
allow arbitrary valid choices, even on repeated calls.

Time is the query ordinal. The query and update maps may use the
current state (at most $2^m$ possibilities), time, fixed parameters
and an independent read-only random tape. An update may use the entire
reply and unlimited temporary computation. Only the state persists,
including any input-dependent tape-head position. The final state,
time, parameters and tape determine the output. The lower bounds
also allow an output computed directly from the last reply
(\sect{matrix}). Extend all maps arbitrarily to inconsistent simulated
histories. The cap $Q$ is worst-case. Success is required on every
input, with well-defined probability at least $2/3$ for randomized
algorithms. All logarithms in asymptotic rates can use any fixed base.

\begin{theorem}[Memory at optimal query complexity]\label{th:threshold}
For every sequence $Z\to\infty$, the optimal query order is
$\Theta(DS)$. The least persistent memory order attaining $O(DS)$
calls is $\Theta(D^2S)$ bits. A deterministic algorithm suffices.
Even with unrestricted randomness, there is an absolute $c_*>0$
such that
\begin{equation}\label{eq:threshold}
 m\le c_*D^2S\quad\Longrightarrow\quad
 Q=\Omega\!\left(DS\min\{(D/\ell)^{1/4},Z^{13/24}\}\right).
\end{equation}
The lower bounds hold also for strictly convex $C^\infty$ losses
when a call supplies the entire function on a small ball about the
query. One may take radius $u/2$ and gradient Lipschitz bound $13D/u$,
with $u=2^{-128\lceil L+\ell+1+m/D\rceil}$.
\end{theorem}

Both factors inside the minimum diverge. The constant in the memory
cutoff is small and we do not determine the best one. For bounded
$Z$ the projected subgradient method already permits $O(D)$ calls.
We do not determine the memory threshold for bounded $Z$.
The local oracle includes every derivative, but its radius can be
very small and the smoothness bound very large.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Accuracy & Optimal queries & Memory at that order, in bits\\
\midrule
$1/(\sqrt D\log D)$ & $\Theta(D\log\log D)$ & $\Theta(D^2\log\log D)$\\
$D^{-1/2-t}$, fixed $t>0$ & $\Theta_t(D\ell)$ & $\Theta_t(D^2\ell)$\\
$\epsD=\exp(-(\ln D)^2)$ & $\Theta(D\ell^2)$ & $\Theta(D^2\ell^2)$\\
$e^{-D}$ & $\Theta(D^2)$ & $\Theta(D^3)$\\
\bottomrule
\end{tabular}
\end{center}

\noindent
The first row illustrates why both bounds need the same dependence
on precision. A method using $O(D^2L)$ bits there could store a
factor of order $\log D/\log\log D$ more information than the
threshold. Conversely, ruling out every budget $D^{2-\delta}$
for fixed $\delta>0$ would leave even $D^2$ bits undecided.
Theorem~\ref{th:threshold} rules out $D^2$ bits in this example
while allowing arbitrary encodings of the state.

\clearpage
\pdfbookmark[1]{Tradeoffs below the threshold}{tradeoffs}
\section*{Tradeoffs below the threshold}
At smaller budgets a deterministic algorithm faces a further obstacle.
A single objective can be chosen to preserve its exact sequence of
replies while forcing it to reconstruct information repeatedly.

\begin{theorem}[Precision and persistent memory]\label{th:main}
Put $R=\lfloor L/100\rfloor$. For $\ell\le R\le D$ and every $m\ge0$, deterministic algorithms require
\begin{equation}\label{eq:main}
 Q=\Omega\!\left(DR+\frac{D^3R^2}{m+D(R+\ell^2)}\right).
\end{equation}
If $(1+m/(DR))\ell=o(D)$, the same bound holds for an initial
seed of $O(\log D)$ bits, or whenever polynomially many complete
tapes carry total probability greater than $1/3$. For any fixed $\nu>0$, throughout
\[
       (2+\nu)\log_2D\le L\le100D
\]
one may replace $R$ by $L$ in the bound and the memory condition, with
constants depending on $\nu$. For deterministic algorithms the memory
order necessary and sufficient for $O(DL)$ calls in this range is
$\Theta_\nu(D^2L)$ bits.

Each of these lower bounds holds also on strictly convex
$C^\infty$ losses when a call supplies the entire function on a small
ball about the query. For example in \eqref{eq:main} put
$k=\lceil1000(1+m/(DR))\rceil$ and $u=2^{-C(kR+\ell^2)}$.
A radius $u/2$ and a gradient Lipschitz bound $13D/u$ suffice, for $C$
large enough. Here and below constants for a polynomial number of tapes
may depend on its degree. The local oracle includes access to every
derivative. The smoothness bound can grow rapidly with dimension.
\end{theorem}

\begin{corollary}[Three precision scales]\label{cor:regimes}
At $\epsD$, for every deterministic memory budget,
\[
 Q=\Omega\!\left(D\ell^2+\frac{D^3\ell^4}{m+D\ell^2}\right).
\]
In particular $m=O(D\ell^2)$ forces $\Omega(D^2\ell^2)$ calls, and
$O(D\ell^2)$ calls require $\Omega(D^2\ell^2)$ bits.
At $\eps=D^{-2-\nu}$, $m=O(D\ell^2)$ forces $\Omega_\nu(D^2)$ calls.
At $\eps=e^{-D}$, $m=O(D^2)$ forces $\Omega(D^3)$ calls.
All three bounds at these small budgets allow an initial seed of
$O(\log D)$ bits.
\end{corollary}
\noindent These statements follow by substitution in Theorem~\ref{th:main}.
For the following estimates put $K_p=1+m/(Dp)$ for $p>0$.

\begin{theorem}[Randomized tradeoffs]\label{th:rand}
Suppose $Z\to\infty$. For every integer $1\le P\le S/64$,
there is an absolute constant $c_0'>0$ independent of $P$ such that
\begin{align}
 Q&=\Omega\!\left(DP\min\left\{
 \frac{D^{3/8}}{\ell^{1/4}K_P^{1/8}},\ 2^{-8P} Z^{2/3}\right\}\right)
 &&(m\le c_0'D^2P), \label{eq:long}\\
 Q&=\Omega\!\left(\frac{DP}{K_P}\min\left\{
 \frac{\sqrt D}{[\ell(K_P+\ell)]^{1/4}},\ 2^{-8P} Z^{2/3}\right\}\right)
 &&(K_P=o(D)).\label{eq:short}
\end{align}
These bounds include the smooth local model of Theorem~\ref{th:threshold}.
\end{theorem}

\noindent
\textbf{Deducing the threshold.}\enspace
For $P=\lfloor S/64\rfloor$ we have $P\ge S/128$ eventually.
The second entry of each minimum is at least $Z^{13/24}$.
In \eqref{eq:long} the first entry is $\Omega((D/\ell)^{1/4})$
when $m\le c_0'D^2P$. This proves \eqref{eq:threshold} with
$c_*=c_0'/128$. At $\epsD$ and $K=1+m/(D\ell^2)=o(D)$,
\eqref{eq:short} gives
\begin{equation}\label{eq:rand}
 Q=\Omega\!\left(\frac{D^{3/2}\ell^2}{K[\ell(K+\ell)]^{1/4}}\right).
\end{equation}
In particular $O(D\ell^2)$ bits force $\Omega(D^{3/2}\ell^{3/2})$ calls.

\topic{Approaching the transition}
Choosing $P=1$ in \eqref{eq:short} gives, for $K_1=o(D)$,
\begin{equation}\label{eq:coarser}
 Q=\Omega\!\left(\frac{D}{K_1}\min\left\{
       \frac{\sqrt D}{[\ell(K_1+\ell)]^{1/4}},Z^{2/3}\right\}\right).
\end{equation}
For comparison we also prove the following deterministic point bound
in \sect{block}. For any integer $1\le P\le\ell$, let
$M_P=\min\{D/\ell,(2^{-P}Z)^{2/3}\}$. If $K_P=o(M_P)$ then
\begin{equation}\label{eq:coarsed}
 Q_{\rm det}=\Omega\!\left(\frac{DP}{K_P\ell}M_P\right).
\end{equation}
For $m=O(D\ell^2)$ and $\eps=D^{-1/2-t}$ with fixed $t>0$,
taking $P=1$ gives, up to powers of $\log D$, the exponents
$1+\min\{2t/3,1\}$ deterministically and $1+\min\{2t/3,1/2\}$
with unrestricted randomness. At $t>3/2$, \eqref{polyresult}
removes the logarithmic loss in the deterministic bound.

\topic{What was known about the query count}
The unrestricted query rate has a longer history than the bit
threshold. Braun, Guzm\'an and Pokutta~\cite[Theorem~VI.5 of the preprint]{BGP}
give a local-oracle lower bound on a box. Obozov and
Gasnikov~\cite[Table~1, Theorems~2.3--2.4 and Appendix~A.2]{OG}
give the all-dimensions rate
$1+D\log(1+1/(D\eps^2))$ for the unit-ball problem and explain the
box reduction. Their upper bound counts exact real operations.
For $Z\to\infty$ this gives the scale $DS$. We prove both sides in
our model, including the open-ball promise and the bit cost of the
upper bound. Neither of these papers is needed as a premise.

Woodworth and Srebro~\cite[\S4]{WS} ask for the tradeoff between
first-order calls and memory. Their Question~3 concerns a fixed power
saving below quadratic memory at nearly optimal query complexity.
At the optimal query order our bound also detects savings by
arbitrarily slowly growing factors. Their Question~2 asks whether nearly linear
memory can suffice for \emph{some} polynomial query count at intermediate
precisions, including $\epsD$. Our polynomial lower bounds leave that
question open.

\topic{Why the two costs involve the same logarithm}
A cutting plane needs accuracy $\eps$ in the direction of the unknown
minimizer. Enforcing that accuracy separately in every direction on
each cut would spend too many bits when $S\ll\ell$. We round a stream
of rows so that their errors have small operator norm. A separate slack
coordinate per cut lets the optimizer pay the sum of the squared
violations at the minimizer. A leverage estimate keeps only $O(D)$
cuts live. Each can then be stored in $O(DS)$ bits.
On the lower-bound side, a query that reaches the useful part of
the loss has to approximate a matrix product. We omit a random set
of rows and replay several possible continuations of one memory
state. If too many continuations succeed, their products determine
too much about the omitted rows.

\section*{Comparison with memory lower bounds}
Classical oracle complexity studies the information in successive
answers~\cite{NY}. With a bound on the state between calls, Marsden,
Sharan, Sidford and Valiant~\cite{MSSV} proved a polynomial query penalty
for randomized methods at small memory. Blanchard, Zhang and
Jaillet~\cite{BZJlow} proved a deterministic penalty throughout
polynomially subquadratic space.

\topic{Precision on both axes}
Blanchard, Zhang and Jaillet~\cite[Theorem~3.3 and Appendix~C]{BZJup}
already include $\ln(1/\eps)$ in both memory and query bounds. Here
are their stated alternatives on the unit ball for sufficiently small
inverse-polynomial or finer tolerances and $0\le\delta\le1$.
Write $L'=\ln(1/\eps)$. Either memory reaches the middle column or
the query lower bound on the right applies. The tilde hides powers
of $\ln D$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Problem and algorithm & Memory in bits & Query lower bound\\
\midrule
Minimization, deterministic & $D^{2-\delta}L'$ & $\widetilde\Omega(D^{1+\delta/3}L')$\\
Minimization, randomized & $D^{5/4-\delta}L'$ & $\widetilde\Omega(D^{1+4\delta/3}L')$\\
Separation feasibility, deterministic & $D^{2-\delta}L'$ & $\widetilde\Omega(D^{1+\delta}L')$\\
\bottomrule
\end{tabular}
\end{center}
Their Appendix~C refines the row discretization and uses rescaling
to gain a factor $L'/\ln D$ in queries. It works out the randomized
case (Theorem~C.5, $\eps\le D^{-8}$) and sketches the extension to
adaptive constructions immediately afterward.

At $\eps=e^{-D}$ and $m=O(D^2)$, take $\delta=1-\gamma$ for fixed
$0<\gamma<1$. The deterministic minimization row already gives
$\widetilde\Omega(D^{7/3-\gamma/3})$ calls since the memory threshold
is $D^{2+\gamma}$. Theorem~\ref{th:main} gives $\Omega(D^3)$ here.
At $L\asymp\ell^2$ it also detects every saving $m=o(D^2L)$, however
slowly $m/(D^2L)$ tends to zero. The earlier alternatives with
logarithmic losses do not force $Q/(DL)\to\infty$ for all such savings.

\topic{Randomization and accuracy}
At $\eps=\exp(-\log^5 D)$, Chen and Peng~\cite[Theorem~1.1]{CP}
prove that for fixed $0<\delta<1$ randomized minimization requires
$\Omega(D^{2-\delta})$ bits or $\Omega(D^{1+\delta/6-o(1)})$ queries.
A lower bound at that finer tolerance need not hold at $\epsD$.

Menart, Nikolov and Shamir~\cite[Theorems~1 and~2]{MNS} state the
following bounds at polynomial accuracies for first-order minimization
on the unit ball. Both assume $m\ge D\log D$. Their randomized result
gives failure probability at least $1-O(1/D)$ on a hard instance.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Algorithm & Accuracy & Upper limit on $m$ & Stated query lower bound\\
\midrule
Deterministic & $1/(4D^{6.5})$ & $D^2/(128\log D)$
 & $\displaystyle\Omega\!\left(\frac{\min\{D^{8/5},D^{8/3}/m^{2/3}\}}{\log D}\right)$\\[6pt]
Randomized & $D^{-7}$ & $D^2/(256\log D)$
 & $\displaystyle\Omega\!\left(\frac{D^2}{\sqrt m\log D}\right)$\\
\bottomrule
\end{tabular}
\end{center}
On the unit ball, take $m=\Theta(D\ell^2)$. At their deterministic
tolerance \eqref{polyresult} gives $\Omega(D^2)$ against
$\Omega(D^{8/5}/\ell)$. At $D^{-7}$, \eqref{eq:short} with
$P=\lfloor S/64\rfloor$ gives $\Omega(D^{3/2}/\sqrt\ell)$ against
$\Omega(D^{3/2}/\ell^2)$. At $\epsD$ their randomized statement applies
by monotonicity, while \eqref{eq:rand} gains a factor $\ell^{7/2}$
over that displayed rate. The comparison also changes with memory.
At $\epsD$ and $m=D^{3/2}$, \eqref{eq:long} gives exponent $21/16$
against $5/4$, ignoring logarithms. At $m=D^{6/5}$ their randomized
exponent $7/5$ is larger than either randomized exponent here.
At $m=D^{8/5}$ their deterministic exponent $8/5$ exceeds the $7/5$
from \eqref{eq:main}. These comparisons are with their statements.
We discuss a conditioning issue in their proof in \sect{posterior}.

Our hard inputs have an interior global minimizer and so belong to the
usual class restricted to the ball. A lower bound on this subclass
also constrains methods for the larger class. We do not infer a
lower bound for our subclass from a lower bound on that larger class.

Blanchard~\cite[Theorems~1--2]{B} and Yu and
Blanchard~\cite[Theorem~1]{YB} study separation feasibility,
the latter at $\eps\le e^{-D}$. A separator can exclude a query
while preserving a feasible body. For minimization every earlier
\emph{value} must still be exact after the last plane is chosen.
The large feasibility penalties therefore do not directly imply
the lower bounds here. None of the tradeoff comparisons is a premise
of our proofs.

\clearpage
\pdfbookmark[1]{Guide to the proof}{roadmap}
\section*{Guide to the proof}
\route{graph}{Graph constraints and the cost of independent queries}
\route{upper}{Rounding a cutting-plane method at the transition}
\route{boxes}{A query lower bound without a memory constraint}
\route{mark}{Replaying continuations with omitted rows}
\route{high}{The randomized lower bounds}
\route{simple}{Public lists and a proof at one scale}
\route{steps}{Orthogonal steps and preservation across scales}
\route{slices}{Simultaneous selection and the deterministic bounds}
\route{smooth}{Exact neighborhoods and smooth strictly convex losses}
\noindent\hyperref[ledger]{\textbf{Appendix~\ref*{ledger}}\enspace Finite examples and their scope}\dotfill\pageref{ledger}\par

\medskip
For the threshold alone, read Sections~\ref{graph}--\ref{high} and
the smoothing argument in \sect{convolution}. Sections~\ref{simple}--\ref{slices}
give the stronger deterministic tradeoff independently of the
randomized argument. Both proofs use Lemma~\ref{row}. They differ in
which data are available to the decoder. In the randomized proof a
fresh label determines the hidden part of a partial objective. In
the deterministic proof the hidden part changes in response to queries,
and the decoder must identify the winning affine piece at every call.

\renewcommand{\theequation}{\thesection.\arabic{equation}}
\section{Graph constraints and the cost of independent queries}\label{graph}
Let $n=\lfloor D/2\rfloor$, $r=D-n$ and $x=(y,z)\in\RR^n\times\RR^r$.
The basic form of the objective is
\begin{equation}\label{template}
 F(x)=\tfrac12\max\{0,\ \|x\|-1/2,\ G(x),\ \sigma\Phi(y)\},
 \qquad G(x)=\|z-Ay\|_\infty .
\end{equation}
Here $A$ is $r$ by $n$, $\|A\|_{\op}\le1/2$ and $0<\sigma<1/4$.
A graph row has slopes $\pm(-A_j,e_j)$, where we identify row vectors
with their transposes as needed. Their norms are at most $\sqrt5/2$.
In this template $\Phi$ is convex, $1$-Lipschitz and bounded above
by $1+\|y\|$. Thus $F$ is globally $1$-Lipschitz. Section~\ref{high}
uses a variant with shifted rows and $2$-Lipschitz frame functions,
with the scaling checked there. Outside the unit ball
the radial score dominates the hidden part. If $\Phi(y_*)\le0$ and
$\|y_*\|\le1/4$, then $x_*=(y_*,Ay_*)$ has norm at most $\sqrt5/8$
and attains zero.

Use the order displayed to break outer ties. In $G$ prefer the least
maximizing row, then a fixed first sign. In $\Phi$ prefer affine scores
to the support functions introduced later and use increasing frame,
stage and list indices within each type. Take the gradient of the
winning affine score or a specified supporting slope of the winning
term, with the factors in \eqref{template}. For the radial norm at zero use the zero subgradient. Each such vector supports the whole maximum.
Time-dependent constructions below will end with one ordered collection
of pieces that gives the complete transcript.

\topic{Why two blocks of coordinates}
At $x=(0,e_j/4)$ the graph term alone can reveal the entire row $A_j$.
On the graph, however, the useful slopes have zero $z$ component and
involve no product by $A$ or $A^\top$. Once a short record identifies
the winning hidden piece, we can recover its exact value and slope
without the unseen rows. This remains true if the algorithm used a
complicated summary of all rows to get to the start of the record.

\subsection{A countable matrix distribution}\label{matrix}
Take $A$ to be a matrix of independent $N(0,1/(400D))$ entries rounded
to the nearest multiple of $\Delta\le D^{-10}$ with fixed ties.
For $0<d\le1$ a unit sphere in dimension $j$ has a $d$-net of size
at most $(1+2/d)^j$. Indeed the open balls of radius $d/2$ around a
maximal $d$-separated set are disjoint in a ball of radius $1+d/2$.
On two $1/4$-nets, the probability that any unrounded bilinear form
exceeds $1/5$ in absolute value is at most $2\cdot9^D e^{-8D}$, by
the Gaussian exponential moment. Approximating each argument in turn
bounds the operator norm by twice the net maximum. Rounding costs at
most $D\Delta$ in Frobenius norm. Hence
\begin{equation}\label{goodnorm}
                     \Pr\{\|A\|_{\op}>1/2\}=o(1).
\end{equation}
All row probabilities below are computed \emph{before} imposing this
norm event. In the fixed distribution we use the zero function if the
norm test fails, with a smooth substitute specified in \sect{convolution}. The rounded matrix has countable support, as do all
subsequent input choices. For a fixed tape no regularity of the
algorithm as a function of a real query or a real reply is required.

\topic{Testing the output}
For the deterministic and short-tape proofs, take a polynomial
horizon of $H$ tested points and suppose the algorithm
makes at most $H-1$ calls. On halting, freeze its state and save a flag
and the query ordinal in $O(\ell)$ extra bits. Use the decoded output
at all remaining positions. A construction on which every tested point
fails therefore rules out such a cap.

The same counts allow an unrestricted output map of the preterminal
state, time, tape and last reply.
At a halting call keep the state \emph{entering} that call and its
ordinal, reusing the state space. Fill any intervening positions with
a fixed query. Repeat the halting query at position $H-1$ and apply the
output map to the fresh reply to obtain point $H$. If the original
halting call is already at $H-1$, use its reply directly. On the
completed fixed oracle the repeated reply is identical, even at a tie.
The two positions lie in the same final block since
$T\to\infty$ in every state count. Thus a replay can compute the last
point within that block without storing a real reply across a boundary.
Only the flag and ordinal add bits, absorbed in the auxiliary charges.
An algorithm making no call already has a state-decoded output. The
graph-free argument imposes no state bound. The proofs for unrestricted
randomness use paired tests instead, as specified in \sect{slots}.

\subsection{What a fixed guess costs}
\begin{lemma}[Row estimate]\label{row}
Fix a family of at most $2^B$ descriptions with a fixed decoder.
Each description nominates at most $q$ rows of $A$. From that
description, the nominated rows and auxiliary data independent of $A$,
the decoder produces $k$ pairs $(Y_j,Z_j)\in\RR^n\times\RR^r$.
Require that $\|Y_j\|\le M_0$, each successive distance from the span
of predecessors exceed $\eta$, and
\[
     \|Z_j-AY_j\|_\infty\le2\sigma,\qquad
     \sqrt n\,\Delta M_0\le\sigma .
\]
If $120\sqrt D\,\sigma/\eta\le1$, the probability of the existence of
such a description is at most
\begin{equation}\label{rowestimate}
              2^B (120\sqrt D\,\sigma/\eta)^{k(r-q)} .
\end{equation}
\end{lemma}
\begin{proof}
Fix the independent data and one description, and expose its nominated
rows. Discard the description if the length or distance tests fail. The matrix $Y=[Y_1\ \cdots\ Y_k]$ satisfies
$\det(Y^\top Y)^{1/2}>\eta^k$ by Gram--Schmidt. For an unexposed,
unrounded row $a$, the law of $Y^\top a$ is centered Gaussian with
covariance $Y^\top Y/(400D)$. Its density is bounded by
$(20\sqrt{D/(2\pi)})^k/\sqrt{\det(Y^\top Y)}$ by a linear change of
variables. Rounding changes each coordinate by at most $\sigma$.
Consequently the products have to lie in a specified cube of side
$6\sigma$. Multiply its volume by the density bound and use independence
over the remaining rows. A union bound proves \eqref{rowestimate}.
\end{proof}

Our records use fixed fields with null entries for unused positions.
A description need not be consistent with any actual run. In particular
we guess the initial state, and never condition on the event that the
algorithm really reached it. A one-bit example explains the distinction.
If a state stores the parity of two independent fair bits, the state
alone says nothing about the second bit. Observing the first bit as
well determines the second. In a replay, conditioning on the state
could similarly destroy the independence of the remaining rows.

\subsection{Why the state must be guessed}\label{posterior}
In the marked subspace game of Menart, Nikolov and
Shamir~\cite[Algorithm~1, Lemma~5 and Appendix~B.5]{MNS}, let
$\widetilde A$ consist of the rows never returned. Let $\mathcal F_t$
be generated by the initial message $B$, the hint $q$, the queries
$u_1,\ldots,u_t$ and the returned rows $\widehat a_1,\ldots,\widehat a_t$.
In their notation the posterior sets are
\[
 G(\beta,t)=\{u\in\mathbb S^{d-1}:
   \Pr(\|\widetilde A u\|_\infty\le d^{-4.5}\mid\mathcal F_t)\ge\beta\}.
\]
The claimed inclusion is that for each fixed $\beta_0\in[0,1]$,
with probability at least $1-d^{-3}$ over $A$,
$G(2^{4t\log d}\beta_0,t)\subseteq G(\beta_0,0)$ simultaneously at
all query times $t$. The following one-query example violates this
inclusion for an allowed message.

Take even $d$, $d'=d/2$ independent uniform unit rows, and no hint.
Query $u_1=e_1$ with offset zero on row one and three on all other
rows. The game permits arbitrary real offsets. The score of row one
is at least $-1$, all others are at most $-2$, so
$\widehat a_1=A_1$ and $\widetilde A$ consists of rows two through $d'$.

In a fixed $d^{-5}$-net of the sphere take the first index $J$ for
which $\|\widetilde A u_J^{\rm net}\|_\infty\le d^{-5}$.
It exists by approximating a unit null vector. Use
$m_1=\lceil d\log_2(1+2d^5)\rceil$ bits with padding and
$k=\lceil32\max\{m_1/d,\log d\}\rceil$. These satisfy the restrictions
of their Proposition~1 for large $d$, including $m_1\le d^2/(64\log d)$.
Extract an independent uniform $m_1$-bit string $K$ from row one.
For instance, take the first bits of the continuous conditional
distribution function of its second coordinate given the first,
evaluated at that coordinate. Thus even the winning scalar score
does not disclose the string. Send $B=J\oplus K$.

Before the reply $\mathcal F_0$ gives no information about
$\widetilde A$. For any fixed unit vector the test probability is at
most $(C d^{-4})^{d/2-1}<2^{-d}$, since a sphere coordinate has
density bounded by $C\sqrt d$ (proportional to $(1-t^2)^{(d-3)/2}$).
After the reply $\mathcal F_1$ determines $J$. The conditional test
probability for the recovered net point is one. Since the net is
finite, the assertions for its individual indices hold simultaneously
almost surely. Taking $\beta_0=2^{-d}$ gives a member of
$G(2^{4\log d-d},1)$ outside $G(2^{-d},0)$ almost surely.
The example concerns only the posterior inclusion. One direction
could itself be marked, so this does not refute the game or
optimization bounds stated in~\cite{MNS}.

\section{Rounding a cutting-plane method at the transition}\label{upper}
The volumetric method of Vaidya~\cite{Vaidya} and the one-level
algorithm of Blanchard, Zhang and Jaillet~\cite[Theorem~3.2 and
Remark~2.1]{BZJup} motivate the upper bound. We use a regularized
determinant as in Obozov and Gasnikov~\cite[\S4.3]{OG}. To store each
normal we need a coarser grid than an individual worst-case error
bound would allow. The two ingredients below are a rounding rule for
a stream and an extra variable for each live inequality.

\begin{prop}\label{upperbound}
For $Z\ge1$, $0<\eps<1/2$, a deterministic algorithm uses
$O(D(1+S))$ calls and $O(D^2(1+S))$ persistent bits. It uses only
queries in the open unit ball and also works for minimization over the
closed ball without an interior minimizer promise.
\end{prop}

\subsection{Rounding the normals}
\begin{lemma}\label{rounding}
Let $T\ge D$ be an integer and $\eta>0$. Given successive pairs
$(w_i,y_i)$ of vectors in $\RR^D$, possibly adaptive, we can choose
$a_i\in\eta\mathbb Z^D$ immediately and deterministically so that
with $e_i=a_i-w_i$,
\[
 \|e_i\|_\infty\le\eta,\qquad e_i^\top y_i\le0,\qquad
 \big\|[e_1\ \cdots\ e_q]^\top\big\|_{\op}\le32\eta\sqrt T
       \quad(q\le T).
\]
Besides any outputs retained, the rule uses $O(D^2+\log T)$ bits
between pairs.
\end{lemma}
\begin{proof}
Scale by $1/\eta$. First round to mesh $2^{-\ell}$, choosing each
error to have nonpositive product with the corresponding coordinate
of $y_i$. Coarsen from mesh $2^{-j-1}$ to $2^{-j}$ for
$j=\ell-1,\ldots,0$. The change is $2^{-j-1}z_i$ where $z_i$ is
zero on even sites of the finer grid and has free signs on odd sites.
At level $j$ break time into blocks of $\lceil D2^{-j}\rceil$ rows.
Only the ternary rows of the current block at each level are saved.

Within a block use the upper barrier of Batson, Spielman and
Srivastava~\cite[Lemma~3.3 of the preprint]{BSS}. Start with $A=0$, $r_0=4D$.
After each choice add $zz^\top$ to $A$ and two to $r_0$, maintaining
\[
 A\prec r_0 I,\qquad \operatorname{tr}(r_0 I-A)^{-1}\le1/4 .
\]
Indeed put $B=(r_0+2)I-A$ and
$\Delta_0=\operatorname{tr}((r_0 I-A)^{-1}-B^{-1})\ge
2\operatorname{tr}B^{-2}>0$ by eigenvalues.
Independent fair signs on the free sites have $\EE zz^\top\preceq I$,
so
\[
 \EE[z^\top B^{-2}z+\Delta_0 z^\top B^{-1}z]\le 3\Delta_0/4 .
\]
Choose the first assignment meeting this bound in a fixed order.
Reversing all signs preserves the bound and ensures $z^\top y_i\le0$
if needed. Then $z^\top B^{-1}z<1$, and rank-one inversion gives
\[
 \operatorname{tr}(B-zz^\top)^{-1}-\operatorname{tr}B^{-1}
 =\frac{z^\top B^{-2}z}{1-z^\top B^{-1}z}\le\Delta_0 .
\]
This argument works for every support, including one determined by
earlier choices.

A block prefix has $r_0\le6D$. Stacking at most $2T2^j/D$ blocks
therefore gives operator norm at most $\sqrt{12T2^j}$ at level $j$.
Sum with weights $2^{-j-1}$. The first rounding costs at most
$2^{-\ell}\sqrt{TD}\le\sqrt T$ in Frobenius norm. This proves the
operator bound, while the meshes sum to one and the signs give the
one-sided inequality. Block lengths sum to at most $2D+\ell$.
The ternary rows and a counter suffice to recompute all barriers.
\end{proof}

\subsection{A potential with one variable per live cut}
The following constants leave slack in the estimates.
\[
 \tau=2^{-80},\quad R_0=2^{50},\quad T=\lceil2^{170}D(1+S)\rceil,
 \quad q_0=8D/\tau,\quad \delta=2^{-60}\eps,\quad
 \eta=\frac{\delta}{32}\sqrt{D/T}.
\]
Allow one coordinate $u_i$ per insertion. With $f_i$ the $i$th
coordinate vector in $\RR^T$, put
\[
 X=(x,u),\quad M=\operatorname{diag}(D I_D,I_T),\quad
 c_i=(a_i,\delta f_i),\quad s_i=c_i^\top X-b_i,\quad v_i=c_i/s_i .
\]
For the current list $I$ of live cuts, minimize over $s_i>0$ the potential
\begin{equation}\label{vol}
 W(X)=\tfrac12 X^\top M X+\tfrac12\ln\frac{\det H}{\det M},
 \qquad H=M+\sum_{i\in I}v_i v_i^\top,\qquad
 \lambda_i=v_i^\top H^{-1}v_i .
\end{equation}
Positive slacks are always possible. The quadratic is coercive and
the determinant ratio is at least one and diverges at a finite
boundary by the rank-one determinant formula. A minimizer exists.
Unused coordinates vanish there. We show uniqueness below. Denote the
center by $(\omega,u)$. The empty list gives center zero.

\topic{Update rule}
Stop at $T$ insertions or if $\|\omega\|>4$. Delete a row of least
leverage if its leverage is below $\tau$, breaking ties by insertion
order. Otherwise stop if $q_0$ cuts are live. In all other cases
insert a cut. If $\|\omega\|<1$, query at $\omega$ and use $w_i=-g$.
At $\|\omega\|\ge1$ use $w_i=-\omega/\|\omega\|$ without a call.
Use Lemma~\ref{rounding} at $(w_i,\omega)$ to form $a_i$, and take
$b_i=\delta\lceil a_i^\top\omega/\delta\rceil$. Thus the new slack at
the old center is nonpositive, even if $a_i=0$. Recenter after each
operation. Return a rounded representative of the best value bin
as described below, or zero if there were no queries.

\topic{Progress}
If the slacks are multiplied by $1+z_i>0$, the change in the
logarithmic part of \eqref{vol} is at least
$-\sum_i\lambda_i\ln(1+z_i)$. Indeed expand the determinant by
Cauchy--Binet on the columns of $M^{1/2}$ and the $v_i$.
Normalize squared minors to probability weights. The inclusion
probability of column $v_i$ is $\lambda_i$, by multiplying its
rank-one term by $1+t$ and comparing linear coefficients. Apply
Jensen's inequality to the logarithm. This argument works at
arbitrary positive slacks. Differentiation yields
$\nabla W=MX-\sum_i\lambda_i v_i$.
For a displacement $h$ put $z_i=v_i^\top h$,
$r=(h^\top Hh)^{1/2}$. Using
$z-\ln(1+z)\ge z^2/(2(1+|z|))$, we obtain
\begin{equation}\label{progress}
 W(X+h)-W(X)\ge \nabla W(X)^\top h+
    \frac{h^\top Mh+\sum_i\lambda_i z_i^2}{2(1+r)} .
\end{equation}
The strict supporting-plane inequality gives uniqueness.

For deletion let $t=\lambda_j<\tau$ be the least leverage. At the
old center the determinant costs at most $t$ in potential. Remaining
leverages increase by
$\gamma_i=(v_i^\top H^{-1}v_j)^2/(1-t)\le t\lambda_i/(1-t)$,
with $\sum_{i\ne j}\gamma_i\le t$. Indeed the matrix
$(v_i^\top H^{-1}v_j)_{ij}$ lies between zero and identity, so the
sum of squares in its $j$th row is at most $t$. With
$A_h=h^\top Mh+\sum_{i\ne j}\lambda_i z_i^2$ we have
$A_h\ge t(1-t)r^2$ since $z_j^2\le tr^2$. The new linear term has
absolute value at most
\[
 t\sqrt t\,r+
    \left(\sum_{i\ne j}\gamma_i^2/\lambda_i\right)^{1/2}\sqrt{A_h}
 \le 3t\sqrt{A_h}.
\]
For $r\le1$, \eqref{progress} on the reduced system bounds the
change upon moving by $A_h/4-3t\sqrt{A_h}\ge-9t^2$.
At $r=1$ this is positive since $\sqrt{t(1-t)}>12t$.
Convexity along the segment from the old center to the new one
puts the new center inside this ellipsoid. The total loss is at most
$2\tau$.

For insertion, the old leverages are at least $\tau$.
When $r\ge32$, \eqref{progress} alone gives a gain of at least
$8\tau$, and adding a rank-one term only increases the determinant.
For $r<32$ first give the new row $c$ a fictitious slack
$s_0=(c^\top H^{-1}c/\theta)^{1/2}$ at the old center,
$\theta=10^{-6}$. The logarithmic part increases by
$\tfrac12\ln(1+\theta)$. The new leverage is
$\gamma=\theta/(1+\theta)$. By rank-one inversion the old ones
decrease by $\gamma_i\ge0$ summing to at most $\gamma$.
At any new feasible point $X+h$ the true new slack is at most
$c^\top h\le s_0\sqrt\theta\,r$. Compare the fictitious slacks
to the actual slacks there. The old rows and quadratic together
contribute at least $\sum_i\gamma_i z_i\ge-\gamma$ by stationarity.
The new row contributes at least $-\gamma\ln(32\sqrt\theta)>\gamma$.
This proves the gain of $8\tau$ also for short moves. Since we start
empty, after $t$ insertions and any intervening deletions the minimum
is at least $6\tau t$.

\subsection{Space and termination}
\begin{proof}[Proof of Proposition~\ref{upperbound}]
Suppose every query so far has gap greater than $\eps/4$.
Put $x^\dagger=(1-\eps/16)x_*$. By the subgradient inequality
and Lipschitz continuity, or by the radial rule, each exact cut has
$w_i^\top(x^\dagger-\omega_i)\ge\eps/16$ at its insertion center.
For $l_i=a_i^\top x^\dagger-b_i$ put $p_i=(R_0-l_i/\delta)_+$.
The one-sided error gives
$l_i\ge\eps/16-\delta+(a_i-w_i)^\top x^\dagger$.
Since $\eps/16\ge(R_0+1)\delta$, Lemma~\ref{rounding} yields
\begin{equation}\label{slackbudget}
 \sum_{\text{all insertions so far}}p_i^2\le
       32^2\eta^2 T\|x^\dagger\|^2/\delta^2\le D .
\end{equation}
This is where the comparison point may violate individual rounded cuts.

At a center let $q=|I|$ and $\Lambda=\sum_{i\in I}\lambda_i$.
Stationarity in $u$ and the spatial equation tested against
$x^\dagger-\omega$ give
\[
 u_i=\lambda_i\delta/s_i,\qquad
 \sum_{i\in I}\lambda_i l_i/s_i+\|u\|^2
 =\Lambda+D\omega^\top(x^\dagger-\omega)\le\Lambda+D/4 .
\]
Negative summands have total magnitude at most
$\sum_i |u_i|p_i\le(\|u\|^2+D)/2$.
Hence the positive sum is at most $\Lambda+3D/4$, and
$D\omega^\top(x^\dagger-\omega)\ge-\Lambda-D/2$.

Write $K=(v_i^\top M^{-1}v_j)_{ij}$ as the sum of the diagonal
$\operatorname{diag}(\delta^2/s_i^2)$ and the positive semidefinite
matrix $(a_i^\top a_j/(Ds_i s_j))_{ij}$ of rank at most $D$.
The leverage matrix is $I_q-(I_q+K)^{-1}$ by matrix inversion.
Adding the second summand increases this matrix by a positive
semidefinite contraction of rank at most $D$. Thus for any subset $J$
\[
 \sum_{i\in J}\lambda_i\le D+
            \sum_{i\in J}\frac{\delta^2}{s_i^2+\delta^2}.
\]
At most $4D/R_0^2$ rows have $l_i<R_0\delta/2$ by
\eqref{slackbudget}. Of the others, those with $s_i<R_0\delta/4$
have $l_i/s_i>2$ and total leverage at most $(\Lambda+3D/4)/2$.
Apply the subset bound to the rest. Rearranging gives
$\Lambda\le3D+32q/R_0^2\le3D+\tau q/8\le4D$.
It follows that $\|\omega\|<4$, and at $q=q_0$ some leverage is
below $\tau$. Neither stop can occur under our supposition.

To bound the minimum, try $x=x^\dagger$,
$u_i=(1-l_i/\delta)_+$ on live rows and zero elsewhere.
Its quadratic cost is at most $D$ and every slack is at least
$\delta$. In $\det H/\det M=\det(I_q+K)$ first factor out identity
plus the diagonal part. Conjugating the remaining rank-$D$ term
by the inverse square root of this factor gives trace at most
$4q/(D\delta^2)$ since $\|a_i\|\le1+\sqrt D\eta\le2$.
Arithmetic--geometric mean on at most $D$ nonzero eigenvalues,
padding with zeros, gives
\[
 \min W\le D+\tfrac q2\ln 2+
     \tfrac D2\ln\left(1+\frac{4q}{D^2\delta^2}\right)
 \le 2^{85}D(1+S).
\]
Here $q\le2^{83}D$ and $1/(D\delta^2)=2^{120}Z^2$.
This contradicts the lower bound $6\tau T$ at the insertion limit.
Thus some query has gap at most $\eps/4$.

Store the live list in insertion order. Relabeling its auxiliary
coordinates does not affect the spatial center. Recompute the center
and leverages from the list in temporary storage. Disjoint mesh cubes
about the normals fit in a ball of radius three, whose volume is at
most $(C/\sqrt D)^D$ by integrating $e^{-D\|x\|^2}$.
Thus a normal takes $\log_2((C/(\eta\sqrt D))^D)+O(1)=O(D(1+S))$
bits by enumeration, since $1/(\eta\sqrt D)=O(Z\sqrt{1+S})$.
The threshold takes $O(L+1)$ bits since $|b_i|\le8+\delta$.
The rounding state and counters fit the claimed space bound.

Finally use bins $\lfloor F(x)/h\rfloor$, $h=\eps/16$.
Keep the minimum bin modulo the smallest power of two exceeding
$8/h+4$. Any two true bins differ by at most $2/h+1$, so centered
modular subtraction compares them exactly even with an arbitrary
vertical translation. Store its point to Euclidean error at most $h$
using a coordinate mesh $h/\sqrt D$, projecting back to the ball on
output. Projection cannot increase the rounding distance to the
queried point. Binning and rounding together lose at most $2h$.
This adds $O(D(L+\ell))$ bits. There are at most $T$ queries, and
all computations between them are allowed by the model.
\end{proof}

\section{A query lower bound without a memory constraint}\label{boxes}
We first prove $\Omega(DS)$ for unrestricted memory. This gives a
simple setting in which to check how exact neighborhoods, adaptive
queries and first visits at successive scales fit together.
The use of boxes is related to~\cite{BGP,OG}. The argument below
works directly with our globally defined loss.

\subsection{A convention for all randomized lower bounds}\label{slots}
Fix a tape. Each of the input laws below has countable support and
is independent of that tape. We prove that every fixed tape succeeds
on less than half the input mass under the proposed cap. Averaging
over tapes gives a fixed input with failure probability greater than
$1/3$. This exchange only uses success events on fixed inputs.

Group tested points into slots. One slot contains a query and,
if the algorithm halts on its reply, its output as a second test.
The second test may use the whole reply. Fill unused tests by
repeating the query, and use dummy points after termination.
An output with no calls gets its own slot. A cap $Q$ thus needs
at most $Q+1$ slots, with at most one extra flag between slots.
In particular no interval boundary splits the halting query from
its output. We can extend the tests by dummy slots indefinitely.
All first entries below are counted by the slot containing them.

In Sections~\ref{boxes}--\ref{high} put
\begin{equation}\label{ucommon}
 u=2^{-128\lceil L+\ell+1+m/D\rceil}.
\end{equation}
We prove hardness at error $2\eps$ for exact restrictions to closed
balls of radius $u$, as well as for point calls. In the point case
use the indicated tie rule. The transfer in \sect{convolution} then
gives the claimed smooth result. The arguments work at any smaller
positive radius of the same dyadic form with an even exponent.

\subsection{A nested sequence of boxes}
Set $a=1/(16\sqrt D)$, $\rho=2^{-8}$, $E=1+\lfloor S/32\rfloor$
and $t_e=\rho^e$ for $0\le e<E$. Draw vectors $v_e$ with all
coordinates independent and uniform on the grid of mesh $D^{-6}$
in $[-1,1]$. Starting from $c_0=0$ put
\[
 c_{e+1}=c_e+a t_e v_e,\quad Y_e=(x-c_e)/(a t_e),\qquad
 H_e(Y)=\max\{2(\|Y\|_\infty-2),\ \|Y-v_e\|_\infty-1/4\}.
\]
Take
\[
 F(x)=\tfrac12\max\{0,\ \|x\|-1/2,\ 
                   \max_{e<E} a t_e^2 H_e(Y_e)\}.
\]
Break ties in displayed order, then by least frame, coordinate and
a fixed sign order. Each term before division has Lipschitz constant
at most two. The point $c_E$ has norm below $1/8$ and value zero,
since there $\|Y_e-v_e\|_\infty\le\rho/(1-\rho)$ for all $e$.

Enter frame $e$ when $\|Y_e\|_\infty\le6$. The entry regions are
nested by $Y_e=v_e+\rho Y_{e+1}$. In units of $a t_e^2$, every
later term is at most
\[
                  2\rho(\|Y_e\|_\infty+2)
\]
by the bound on future displacements. Outside entry, the first
term in $H_e$ beats both the second and every later frame by a
constant margin in these units. This statement holds throughout
the query ball since $u=o(a t_{E-1}^2)$.
Prior replies can therefore be computed using only earlier frames
and the current public term. In particular the first entry slot
and its entering state are determined before drawing $v_e$.
If only the second test enters, the first reply was already
determined without $v_e$. Success at error $2\eps$ requires all
entries, since $a t_{E-1}^2/\eps\ge Z^{1/2}/16$.

\subsection{What the maximum discloses}
From the first entry slot, if present, simulate $J=\lfloor cD\rfloor$
slots omitting later frames, for a small absolute $c>0$.
For analysis also record every current coordinate whose score
$a t_e^2(|Y_{e,j}-v_{e,j}|-1/4)$ is within $4u$ of the maximum
before division at a test center. On its first such occurrence
release the coordinate value $v_{e,j}$. All other current coordinates
can be omitted on the whole ball by the Lipschitz bounds. The
algorithm sees only the prescribed oracle response.

Conditional on this history and earlier frames, the unreleased
coordinates remain independent uniforms on intervals of their grids.
Indeed, given the released values, replay without the unreleased ones.
At each prior test with recorded maximum $M$, each still unreleased
coordinate must satisfy
\[
       |Y_{e,j}-v_{e,j}|<1/4+(M-4u)/(a t_e^2).
\]
Conversely these inequalities reproduce the same history, by induction.
Thus the restrictions on remaining coordinates form a product.

Call a coordinate wide if at least $e^{-2}$ of its grid survives
just before a test, using the natural exponential here. The expected
number of wide releases per test is bounded by an absolute constant.
There is at most one strict winner. For any other release the score
is within $4u$ of the maximum with that coordinate omitted. Fixing
all the others confines its grid value to two intervals of length
at most $8u/(a t_e^2)$. The resulting probability is
$O(D^{-6}+u/(a t_e^2))$ per wide coordinate. This includes ties.

For an unreleased coordinate condition again on the other coordinates
before the reply. Let $p$ be its probability of staying unreleased.
On survival its remaining fraction is multiplied by $p$, since then
the maximum is the one computed without it. Charge $-\ln p$ on
survival and zero on release. The conditional expected charge
$-p\ln p$ is at most $1-p$, including at zero by continuity.
If $R'$ counts distinct releases, all charges together have expectation
at most $\EE R'$. Each narrow release has already paid more than two.
Consequently $\EE R'\le O(J)+\EE R'/2$.

Choose $c$ so that the probability of more than $D/100$ releases
is below $1/100$. Except with probability $o(1)$, every test up to
that many past releases satisfies
\begin{equation}\label{boxfar}
                    \|Y_e-v_e\|_\infty>1/2 .
\end{equation}
Indeed fix a set of at most $D/100$ labels and expose their values.
Replay from entry with just this set. This recovers the path up to
the test if the set was exactly the past releases. Without conditioning
on that event, the probability of being within $1/2$ in every other
coordinate is at most $(1/2+D^{-6})^{.99D}$. There are at most
$2^{D/5}$ sets for large $D$ by the binomial bound, and $2J$ tests.
No guess of the values is needed.

Inside entry, \eqref{boxfar} gives a current score above $1/4$ in
frame units, while all later scores are at most $16\rho=1/16$.
Outside entry the public margin applies. Thus the simulated and
completed replies agree, including on each whole query ball.
Entry into the next frame would require distance at most $6\rho$
in \eqref{boxfar}, and successful output in the last frame is also
excluded. Each frame has probability below $1/50$ of being entered
and failing this argument. By Markov's inequality, with probability
at least $24/25$ fewer than half the frames fail. On success each
remaining frame then costs $J$ slots before the next entry or the
successful output. These segments are disjoint. A cap below $EJ/3$
cannot succeed with the required probability. This proves the
unrestricted $\Omega(DS)$ lower bound.

\section{Replaying continuations with omitted rows}\label{mark}
We turn to Theorem~\ref{th:rand}. We will use $T$ slots to hide one
new direction. A query during these slots may already depend on
the direction. The question is how often such a query can both
align with that direction and lie close to the graph of $A$.
The starting state can depend on every row of $A$.

\subsection{Two choices of interval length}
Use $n,r,A$ from \sect{graph} with $\Delta=2^{-50(P+\ell)}$,
where $1\le P\le S/64$ is integral. We will use the two choices of trial count $b$ and
interval length $T$ in the table.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
 & $b$ & $T$ in slots\\
\midrule
Long intervals, \eqref{eq:long} & $\lceil100\sqrt{D+m/P}\rceil$
  & $\lfloor r/1024\rfloor$\\
Short intervals, \eqref{eq:short} & $\lceil1000(1+m/(DP))\rceil$
  & $\lfloor r/(1024b)\rfloor$\\
\bottomrule
\end{tabular}
\end{center}
Set $\mu=400\sqrt{(b+\ell)/n}$. In the first row take $c_0'$ small
enough, and in the second use $K_P=o(D)$, so eventually
$b\le r/32$, $\mu\le1/4$ and $T\to\infty$.

Fix a tape. The prefix data, fresh label, matrix and offset vector
are mutually independent. The prefix includes a center $c\in\RR^n$
and an orthogonal projection $\Pi$ of codimension $o(n)$.
A fresh label $p$ is uniform on $\{-1,1\}^n/\sqrt n$ and
$v=\Pi p/\|\Pi p\|$, using a fixed unit vector in the range for a
zero projection. The starting state and time may depend on the graph
and on independent row offsets but are fixed before $p$. The starting
ordinal has $O(\ell+\log(P+1))$ bits, as will follow from the horizon.
We allow a default start if the interval is never reached.

In the interval the hidden terms of the partial objective are
determined by the prefix and $p$. The graph enters only through the
maximum of the row scores $|z_j-A_j y|-U_j$. For point queries take
$U_j=0$ and the tie order of \sect{graph}. For radius-$u$ queries
use independent $U_j$ uniform on the $1/u$ equally spaced points of
$[0,\sqrt u)$ starting at zero, with $u$ from \eqref{ucommon}.
All other terms in the maximum are determined by the prefix, label
and public parameters. Neither the matrix nor any offsets are free
data for the simulation. The algorithm can use information about
them through the paid starting state, ordinal and prescribed replies.

For an eligible test let $t>0$ be fixed by the prefix and $s>0$
computable from the query, prefix and unshifted graph maximum.
Assume at every such test
\begin{equation}\label{graphtrial}
 \|y/(ts)\|\le M_0,\quad \sqrt n\Delta M_0\le\sigma,\quad
 G(x)/(ts)\le2\sigma,\qquad
             120\sqrt D\,\sigma/\alpha\le 2^{-P}.
\end{equation}
The tested local vector is $Y=(y-c)/t$.
Eligibility can be tested afterward and need not be used in the
reply rule.

\begin{lemma}[Correlation with the current label]\label{sample}
For either interval length, except with probability $o(D^{-5})$
over the matrix, offsets and fresh label, every eligible test satisfies
\begin{equation}\label{current}
             |v^\top Y|\le(\mu/4)\|\Pi Y\|+2\alpha s .
\end{equation}
The estimate is uniform over the fixed prefix data and the rule
selecting the start before the fresh draw.
\end{lemma}

\subsection{Finding witnesses}
For a fixed unit vector $w$, $\Pr(|w^\top p|>a)\le2e^{-na^2/2}$
by multiplying sign moments and using $\cosh x\le e^{x^2/2}$.
A $1/2$-net in dimension $d$ bounds a projection length by twice
the largest absolute net correlation and has size at most $5^d$.
Thus $\|\Pi p\|\ge1/2$ except with probability $e^{-\Omega(n)}$.
For any fixed space of dimension less than $b$, project it by $\Pi$
and adjoin $\Pi c$. The probability that $v$ has projection longer
than $\mu/4$ on this enlarged space is at most
\[
 e^{-\Omega(n)}+2\cdot5^b e^{-n\mu^2/512}\le
                      \gamma,\qquad \gamma=2^{-10(b+\ell)} .
\]
For the last inequality use the net on the removed space at
threshold $\sqrt3/4$ and $\mu\le1/4$. If all eligible columns
$y/(ts)$ lie within $\alpha$ of the fixed space, $\Pi Y$ lies within
$\alpha s$ of the enlarged one. Orthogonal projection onto it gives
\eqref{current} outside this exception.

Call a trial bad if some eligible test violates \eqref{current}.
Repeat it with independent labels from the same time and state
on the same matrix and offsets. In each bad trial look for an
eligible column farther than $\alpha$ from the span of earlier
witnesses, using the first such column. Given the earlier trials,
the probability of a bad trial with no such witness is at most
$\gamma$. The estimate remains true if we demand additional events
of a bad trial when counting it. We never condition a new label on
satisfying those events.

\subsection{How many rows must a replay use?}\label{names}
At each test name the first maximizing unshifted row to compute $s$.
For a point reply this is enough. For a local reply also name all
rows whose shifted scores are within $4u$ of the largest shifted row
score at the center. On $\|A\|_{\op}\le1/2$ these rows determine
the graph throughout the ball, since each row is $2$-Lipschitz.
We need a bound for one long trial or for all $b$ short trials
combined, in either case at most $r/512$ tests.

Let $q=\lfloor r/8\rfloor$. The probability on the norm event
of reaching $q$ distinct close rows is at most
$2^{-\Omega(D(L+\ell)+m)}$. To see this, fix all the independent
labels and stop at the $q$th first appearance, truncating the last
list if needed. Guess the start state and ordinal and for each new
row its index and test position. This takes at most
\[
        m+O(\ell+\log(P+1))+2q\ell
\]
bits. Reset the state between trials. Reveal these matrix rows and
defer their offsets to the guessed first appearances. At a test,
all rows seen so far, including the new ones, suffice for the
restriction on a correct schedule. The unshifted row used for $s$
is unnecessary for computing replies. At the stopping test only
the center is needed. After the first new row at a test, each
additional new offset must fit an interval of length $8u$ determined
by the first one and the center. For a fixed guess its conditional
probability is at most $8\sqrt u+u\le u^{1/3}$. There are at least
$q-r/512$ such factors. Since $(q-r/512)128/3>2D$ eventually,
they pay for all guesses. The estimates before the union bound use
independent offsets without conditioning on the guess being correct.
This proves the claim. Off this exceptional event, fewer than $r/6$
rows are named, including the unshifted maxima.

\subsection{The two replay counts}
\begin{proof}[Proof of Lemma~\ref{sample}]
For short intervals let $p_0$ be the conditional probability of a
bad trial given the matrix and offsets, setting it to zero on norm
failure. The probability of $b$ bad trials supplying $b$ witnesses
on the norm event is at least $\EE(p_0-\gamma)_+^b$ by successive
conditioning. Outside the exception in \sect{names}, choose
$\lfloor r/2\rfloor$ rows missed by all trials.

Fix the fresh labels independently, and guess this omitted set,
the common state, time and witness positions. Expose the complement
and all offsets. Run the partial simulations using only rows of the
complement. When the guess is correct, all replies and all needed
scales are identical, including at ties. Even on an incorrect guess
this defines candidate columns (discard undefined scales).
Lemma~\ref{row} applied to those columns and $z/(ts)$ gives
\begin{equation}\label{jointshort}
 \EE(p_0-\gamma)_+^b
 \le 2^{m+r+O(b\ell+\log(P+1))-bP\lfloor r/2\rfloor}
       +2^{-\Omega(D(L+\ell)+m)} .
\end{equation}
Here $m\le DbP/1000$, $b\ge1000$. Both terms are
$2^{-\Omega(DbP)}$, since $DbP=O(DP+m)$.
Taking the $b$th root bounds $\EE p_0$ by
$\gamma+2^{-\Omega(DP)}$.

For long intervals the union of names could exhaust the rows.
Instead use cell sampling~\cite{PTW}. Choose $b$ rows uniformly to
omit, independently of everything. Call a trial covered if it names
none of these rows. Any trial naming at most $r/6$ rows has coverage
probability at least $(3/4)^b\ge2^{-b/2}$, by sampling without
replacement and $b\le r/32$. Now let $p_0$ be the probability over
one fresh label of a bad, covered trial with at most $r/6$ names,
given the matrix, offsets and omitted set, again zero on norm failure.
Independent repetitions and the same projection argument give
\[
 \EE(p_0-\gamma)_+^b
 \le 2^{m+O(b\ell+\log(P+1))-b^2P}\le 2^{-3b^2P/4}.
\]
Indeed we can fix the omitted set as well as the labels before
exposing the complement, so the set costs no bits. Now
$m\le b^2P/10^4$ and $b\ge100\sqrt D$. Taking roots and using coverage,
the probability of a bad trial on the norm event is at most
\[
 2^{b/2}(\gamma+2^{-3bP/4})+2^{-\Omega(D(L+\ell)+m)} .
\]
Adding the exponentially small norm exception in both arguments
finishes the proof.
\end{proof}

\section{The randomized lower bounds}\label{high}
The direction used in the current interval can be more correlated
with a query than any future direction. We impose its constraint
immediately, then shrink the affine slopes to balance the two
correlations. This is why a fourth root appears in the memory
penalty at the threshold.

The shielding construction builds on Bubeck, Jiang, Lee, Li and
Sidford~\cite[\S\S2.3--2.4]{BJLLS} and the use of a wall for memory
bounds by Menart, Nikolov and Shamir~\cite[\S5]{MNS}. The decreasing
weights, residual spaces, comparison of lines and neighborhood
argument follow Peng and Wu~\cite[\S\S9.2--9.5 and 13.1]{PW}.
Here sequential calls can depend on the current label and reveal
matrix rows. We use Lemma~\ref{sample} for the first difficulty and
a support whose curvature at a winning value scales with that value.

\subsection{Scales and objective}
Use $P,b,T,\mu,\Delta$ from \sect{mark}. Define
\begin{align}
 B&=\min(P,\ell),\qquad E=1+\lfloor P/\ell\rfloor,\qquad
 \rho=2^{-4\ell},\qquad t_e=\rho^e\quad(0\le e<E),\nonumber\\
 \tau_0&=100\sqrt{\ell/n},\qquad
 \tau=\max\{\sqrt{\tau_0\mu},\,2^{48+8P}Z^{-2/3}\},\qquad
 \mu_*=\max\{\mu,\tau\},\nonumber\\
 \beta&=\tau/\mu_*,\qquad \alpha=\mu_*/1024,\qquad
 \sigma=10^{-6}\alpha\,2^{-P}/\sqrt D,\nonumber\\
 N&=\lfloor B/(1000\tau)\rfloor,\qquad
 a=1/(4\sqrt N),\qquad \delta=\beta a\,2^{-B/4}/64,\label{rparam}\\
 a_i&=a(1-4\tau)^{i-1},\qquad d_i=(1-20\tau)^{i-1},
 \qquad h_i=\beta a_i\qquad(1\le i\le N).\nonumber
\end{align}
Since $P\le S/64$, $\tau=o(1)$ uniformly. We have
$\tau_0\le\beta\tau$, $\beta\mu_*=\tau$,
$\tau\le\beta\le1$, $N=o(n)$ and $t_e\ge2^{-4P}$.
Moreover $d_i h_i\ge\beta a e^{-48\tau N}\ge64\delta$
by $\ln(1-t)\ge-2t$ for $0\le t\le1/2$.
Here $\rho=o(\delta)$ since $B\le\ell$, $N\le n$ and
$\beta\ge\tau_0$. The resulting margin is uniform in the frame index.
\begin{equation}\label{rgap}
 \frac{\sigma t_{E-1}^2\delta}{\eps}
 \ge 2^{-36}\frac{Z\tau^{3/2}2^{-10P}}{\sqrt B}
 \ge 2^{36}\frac{2^{2P}}{\sqrt B}.
\end{equation}
Indeed $\alpha\beta=\tau/1024$ and $a\ge\sqrt{\tau/B}$.
The second inequality uses the second entry defining $\tau$.

In each frame draw independent sign labels as in \sect{mark},
independently across frames and of the graph. Suppressing the frame
index, project the $i$th label off
$P_{i-1}=\operatorname{span}(v_1,\ldots,v_{i-1})$ and normalize to
obtain $v_i$, with the stated fallback. Define
\begin{align*}
 W_j(Y)&=\max\left\{\frac{w^\top Y-h_j}{1+\|w\|^2}:
 w\in P_{j-1}^\perp,\ \|w\|\le1,\ 
 |v_l^\top w|\le\tau_0\ (j\le l\le N)\right\},\\
 \Phi_e(Y)&=\max\{0,\ 2(\|Y\|-1/3),\
             \max_{j\le N}d_j(h_j-\beta v_j^\top Y),\
             \max_{j\le N}d_j W_j(Y)\},\\
 y_e^*&=\sum_{j=1}^N a_jv_j,\qquad c_0=0,\qquad
 c_{e+1}=c_e+t_e y_e^*,\qquad Y_e=(y-c_e)/t_e,\\
 F(x)&=\tfrac12\max\{0,\ \|x\|-1/2,\ 
       \max_j(|z_j-A_jy|-U_j),\
         \sigma\max_{e<E} t_e^2(\Phi_e(Y_e)-\delta)\}.
\end{align*}
The terms using $W_j$ are called walls. Each is the maximum of
affine functions. At a positive winning value the maximizer is
unique, as proved below. Use its supporting slope
$w/(1+\|w\|^2)$ with the displayed multipliers. Resolve ties in
displayed order, earliest frame first, then least index within each
type, using the graph convention of \sect{graph}.

At $y_e^*$ all affine scores vanish and any wall numerator is
at most $\tau_0\sum_{l\ge j}a_l-h_j\le-3h_j/4$.
Thus $\Phi_e(y_e^*)=0$ and $\|y_e^*\|\le1/4$.
Each $\Phi_e$ is convex and $2$-Lipschitz. At $y=c_E$ the argument
of each $\Phi_e$ is within $\rho/(4(1-\rho))$ of $y_e^*$.
Hence the loss vanishes at $(c_E,Ac_E)$, of norm below $1/3$,
and is globally convex and $1$-Lipschitz on the matrix norm event.
As in \sect{matrix} use the benign substitute on its complement.

\subsection{When a frame becomes visible}
A test enters frame $e$ if
\begin{equation}\label{enter}
       \|x\|\le1,\qquad \|Y_e\|\le1,\qquad G(x)\le2\sigma t_e^2 .
\end{equation}
These regions are nested. Outside the unit ball the outer radial
score beats all hidden scores since $\Phi_e(Y)\le1+2\|Y\|$
and $\|c_e\|\le1/3$. In units of $\sigma t_e^2$ each later frame
is bounded by
\begin{equation}\label{later}
                \rho^2+2\rho(\|Y_e\|+1/3)
\end{equation}
by the center displacement. For $\|Y_e\|>1$ the current radial
term beats $a+\|Y_e\|$ and \eqref{later} with constant slack.
For $\|Y_e\|\le1$ we have $\Phi_e\le4/3$, so if the graph test
fails the shifted graph beats this frame and every later one.
These margins persist on the entire radius-$u$ ball since, uniformly,
\begin{equation}\label{movemargin}
  (\sqrt u+2u)/(\sigma t_e^2)=o(\tau_0\delta),\qquad
                          u/t_e=o(\tau_0\delta)
\end{equation}
by \eqref{ucommon}, \eqref{rparam} and $P\le S/64$.
Thus outside entry, the current public radial term and all earlier
frames suffice together with the outer public and graph terms.
In particular no sign of this or any later frame is needed, and
the gap is greater than $2\eps$ by \eqref{rgap}.

From the first entry slot, if any, simulate $N$ successive intervals
of $T$ slots. Keep the preceding frames and omit later frames.
In interval $i$ keep the public terms and only the first $i$
affine scores and walls in frame $e$. In these walls impose just
the slabs with $l\le i$, \emph{including} $l=i$. A slot gets the
same partial oracle for both its tests. As in \sect{slots} we may
assume the cap is below $ENT$ and continue with dummy slots.
Thus ordinal costs are $O(\ell+\log(P+1))$ since $NT\le D^2$.
The state and ordinal before the first entry slot use only the
graph, offsets and preceding frames. For a later interval they
may also depend on that frame's earlier labels, but are fixed
before its fresh label. This assertion refers to the partial
simulation, without conditioning on any agreement with the final loss.

\subsection{Two correlations and a crossing}
At a center satisfying \eqref{enter} set
\[
 s=\max\{\delta,G(x)/(\sigma t_e^2)\},\quad Y=Y_e,\quad
 w_-=\|\Pi_{P_{i-1}^\perp}Y\|,\qquad w=\|\Pi_{P_i^\perp}Y\|.
\]
For Lemma~\ref{sample} use $t=t_e$, $c=c_e$,
$\Pi=\Pi_{P_{i-1}^\perp}$ and $M_0=1/(t_e\delta)$.
Indeed $G(x)/(t_e s)\le\sigma t_e$ and
$\sqrt n\Delta/(t_e\delta)\le\sigma$ by \eqref{rparam}.
The last condition of \eqref{graphtrial} follows from $\sigma$.
Fix all preceding labels independently of the graph and average
the estimate over them. For $l>i$ a simulated point is fixed before
label $l$. The projection of $Y$ off $P_{l-1}$ has length at most
$w$. Applying the one-vector sign bound at $\tau_0/4$ to its unit
direction and the normalization estimate, then taking a union over
at most $2D^3$ comparisons, gives with probability $1-o(1)$ per frame
\[
 |v_i^\top Y|\le(\mu_*/4)w_-+2\alpha s,\qquad
 |v_l^\top Y|\le(\tau_0/2)w\quad(l>i).
\]
Use $w_-\le w+|v_i^\top Y|$ and $\mu_*\le1/4$.
Multiplying by $\beta$ gives at most $\tau w/2+\tau s/256$
for the current direction and $\tau w/2$ for a future one.

For the local case now move anywhere in the ball. Use $Y,w$ for
the moved quantities and keep $s$ from the center. By
\eqref{movemargin}, for every $l\ge i$,
$\beta|v_l^\top Y|\le\tau w/2+\tau s/128$.
For $l>i$ we also have $|v_l^\top Y|\le\tau_0 w/2+2u/t_e$.
These bounds include the point case. Let $V$ be the maximum
of the partial $\Phi_e(Y)$ and the shifted graph in units of
$\sigma t_e^2$, before subtracting $\delta$ from the frame.
Testing a unit vector along the residual off $P_i$ in the current
wall (any unit in that space when $w=0$) gives
\begin{equation}\label{cross}
 V\ge B_i(w)-\tau s/128,\qquad
 B_i(w)=d_i\max\{h_i-\tau w/2,\ (w-h_i)/2\}.
\end{equation}
For $w\le3h_i$ the first line gives
$B_i(w)\ge(1-3\tau/2)d_i h_i$, and above $3h_i$ the second
does as well. The shifted graph differs from the center's
unshifted graph by $o(\tau_0\delta)$ in these units.
If $s>\delta$ it gives $V\ge s-o(\tau_0\delta)$.
Together with \eqref{cross} and $d_i h_i\ge64\delta$ this implies
$s\le2V$ and $V\ge32\delta$, also when $s=\delta$.

For $j=i+q>i$ the affine and wall terms are bounded respectively by
\[
 d_j(h_j+\tau w/2)+\tau s/128,\qquad d_j(w-h_j)/2 .
\]
The latter follows by maximizing $(rw-h_j)/(1+r^2)$ on $0\le r\le1$,
where it is nondecreasing. At $w=3h_i$, ignoring the additive error
and dividing by $d_i h_i$, the two bounds are at most
$e^{-20q\tau}(1+3\tau/2)$ and $e^{-20q\tau}(1+2q\tau)$,
using $1-(1-4\tau)^q\le4q\tau$. Both are at most $1-16\tau$
eventually. Below $3h_i$ use monotonicity and the lower bound on
$B_i$. Above it the slopes are at most $(1-20\tau)d_i/2$.
Hence both scores are at most
\[
           (1-10\tau)B_i(w)+\tau s/128\le(1-9\tau)V .
\]

\subsection{Exact agreement and the count}\label{survive}
Consider any partial wall attaining $V$ after multiplication by $d_j$.
Its unweighted value $W$ is at least $V>0$. At this value the maximizing
vectors are exactly the maximizers, with maximum zero, of
\[
                v^\top Y-h_j-W(1+\|v\|^2)
\]
over the partial feasible set. Strict concavity gives uniqueness.
Fix the components in $P_i$ of the maximizing vector. The remaining
choice is projection of the residual of $Y/(2W)$ onto a ball.
It is a nonnegative multiple of the residual of $Y$, with multiplier
at most $1/(2W)$ and norm at most one. Thus every missing constraint
holds on it since $\tau_0/2+u/(t_e W)<\tau_0$. A winning wall keeps
its value and slope exactly. A losing wall can only decrease.

If the graph attained $V$, the missing scores already lose before
the subtraction. Otherwise a current maximizer survives and the
graph may still win after the subtraction, identically in both
versions. In either case the maximum is at least $V-\delta$, so
\eqref{later} excludes every subsequent frame, since $\rho=o(\delta)$
and $\|Y\|\le1+u/t_e$. Earlier frames were retained in full.
This proves equality throughout the neighborhood and preserves the
tie choice at the center. The exterior argument covers all other
centers. Inductively the entire segment agrees with the fixed loss.

Entry into frame $e+1$ would require
$\|Y_e-y_e^*\|\le\rho$ and $G(x)/(\sigma t_e^2)\le2\rho^2$.
The completed current frame before subtraction and the graph would
then have maximum at most $2\rho$, contradicting the preserved bound
$V\ge32\delta$ at the center. In the final frame \eqref{rgap}
rules out success at every tested point. Just as in \sect{boxes},
the expected fraction of entered frames for which the comparison
fails, as a fraction of all $E$ frames, is $o(1)$. No union bound
over $E$ is needed, even for arbitrarily large $L$.
A cap below $ENT/3$ therefore gives success probability $o(1)$
over the input law for each fixed tape.

Finally $EB=\Theta(P)$ and $N=\Theta(B/\tau)$.
For long intervals $\mu=\Theta((K_P/D)^{1/4})$ and $T=\Theta(D)$.
For short intervals $\mu=\Theta(\sqrt{(K_P+\ell)/D})$ and
$T=\Theta(D/K_P)$. Substitution in \eqref{rparam} and averaging over
tapes prove \eqref{eq:long} and \eqref{eq:short} for the point and
nonsmooth local oracles. With \sect{boxes} and Proposition~\ref{upperbound}
this proves the threshold as well, subject only to the smooth
transfer in \sect{convolution}.

\section{Public lists and a proof at one scale}\label{simple}
Menart, Nikolov and Shamir's marked subspace game with a
hint~\cite[\S3]{MNS} asks whether a player can find a vector nearly
orthogonal to the matrix rows yet far from a marked subspace.
We use the same geometric idea.
A \emph{mark} is a subspace that approximates the informative query
directions to a specified tolerance. Here the constraint is proximity
to the graph of $A$, and a record of the winners lets us reconstruct
a run without storing its mark. A \emph{stage}
is a period with the same mark and the same new collection of affine
scores. When a query escapes the mark, we enlarge it before answering.
A stage may offer a different slope for every point of a fine net.
Only the winning slope has to be recorded at a point query.

We first develop this construction for \eqref{eq:coarsed}. Its shorter
sequence of stages permits a simple choice of directions.
Sections~\ref{steps} and~\ref{slices} keep the rule for recording
inequalities and change how we choose directions.

\subsection{Changing a Gaussian mean}\label{change}
Let $V\sim N(0,I/n)$ and $Z_0\sim N(0,I/(nb))$ be independent in any
dimension at most $n$, with $b\ge1$. Put $\mu_b=\mathcal L(Z_0-V)$.
For measurable $A_0$ of $\mu_b$-mass at least $p/2$ let
$f(v)=\Pr\{Z_0-v\in A_0\}$. Then
\begin{equation}\label{shift}
 \Pr\{f(V)\ge p/4\}\ge p/4,\qquad
 f(v)\ge f(w)^2\exp(-nb\|v-w\|^2).
\end{equation}
The first assertion uses $0\le f\le1$ and its mean. For the second,
write $f(w)$ as an integral against the law centered at $-v$.
Completing the square gives second moment $\exp(nb\|v-w\|^2)$ for the
density ratio, so Cauchy--Schwarz proves \eqref{shift}.

Here are the probability estimates used throughout. For a $1$-Lipschitz
$h$, each tail of $h(V)$ at distance $t$ from its mean is bounded by
$\exp(-2nt^2/\pi^2)$. Indeed take an independent copy $V'$ and use
Jensen to bound the centered moment generating function by that of
$h(V)-h(V')$. Along $X_\theta=V'\cos\theta+V\sin\theta$, integrate
$\nabla h(X_\theta)^\top X'_\theta$ from $0$ to $\pi/2$. Jensen for the
uniform average over this interval and independence of $X_\theta$ and
$X'_\theta$ bound the moment at parameter $s$ by
$\exp(\pi^2 s^2/(8n))$. Smooth convolution with kernels of shrinking
compact support approximates any Lipschitz $h$ uniformly, preserving
the Lipschitz bound. Optimize in $s$ for the two tails. We will also
use $\EE e^{t\|G_d\|^2}=(1-2t)^{-d/2}$ for a standard Gaussian in
dimension $d$, obtained by integrating its density for $t<1/2$.
Markov's inequality at fixed positive or negative $t$ gives exponential
tails for any fixed proportional deviation of $\|G_d\|^2$ from $d$.

Apply the first estimate to distance from $\{w:f(w)\ge p/4\}$. The
lower tail and the atom at zero bound the mean by
$\pi\sqrt{\ln(4/p)/(2n)}$. The upper tail and \eqref{shift} now give,
for $s\ge1$, with an absolute $C$,
\begin{equation}\label{hit}
  \Pr_V\{ f(V)< \exp[-Cb(\ln(4/p)+s)]\}\le e^{-s}.
\end{equation}
This remains true for a projection onto a subspace, with the original
denominator $n$ in the variance.

\subsection{One direction for many tests}\label{listsA}
Set $c=10^{-9}$, $p=D^{-10}$, $\lambda=400\ell$, and take
$1\le N\le cn/\ell$, $k\ell=o(D)$. A public list is a fixed finite
set of vectors indexed before $A$ or any run is chosen.
\begin{lemma}\label{simplelist}
There are two public lists with $O(k\ell)$ bits per index. Every first
entry $v$ and second entry $r'$ satisfy
\[
          3/4\le\|v\|^2\le4,\qquad \|r'\|\le2,\qquad
                         |v^\top r'|\le1/8.
\]
Consider $\|S\|\le\sqrt{5N}$, at most $D^3$ vectors $g_j$ of norm at
most four with probability weights $w_j$, and at most $(4D^8)^k$ sets
of $\mu_1$-mass at least $p$. Each set is the intersection of the
closed radius-four ball with at most $D^4$ closed halfspaces.
One can choose a common first entry $v$ such that
\begin{equation}\label{simplemoment}
       |v^\top S|\le1/16,\qquad
       \sum_j w_j e^{\lambda g_j^\top v}\le e^{16\lambda^2/n},
\end{equation}
and each set contains $r'-v$ for some second entry $r'$. An empty
weighted family imposes no condition.
\end{lemma}
\begin{proof}
We first reduce to a finite family of inputs. Normalize each nontrivial
halfspace as an upper bound with a unit normal and threshold in
$[-4,4]$, discarding vacuous constraints. Partition the coefficients
and thresholds at mesh $D^{-40}$. Keep one actual tuple per occupied
cell and tighten each of its thresholds by $D^{-37}$. Membership on
the ball then implies membership for every tuple in that cell since
$4\sqrt n D^{-40}+D^{-40}<D^{-37}$. A unit projection has density at
most $\sqrt n$, so even $D^4$ such losses cost less than $p/2$.
Include $S$, the vectors and weights at mesh $D^{-100000}$, with
lengths recorded separately. For $\|v\|\le2$ the variation of the
weighted sum is $o(\lambda^2/n)$ by $e^{8\lambda}\le D^{5000}$ for
large $D$. The scalar product changes by $o(1)$. A single set uses
$O(D^5)$ coordinates. The logarithm of the total number of cells is
$D^{O(k)}$.

For a fixed representative use \eqref{hit} with $b=1$,
$s=40k\ln D$. Except with probability $(4D^8)^kD^{-40k}$, every
tightened set has conditional probability at least $D^{-C_1 k}$.
Also $\Pr\{|V^\top S|>1/32\}\le2e^{-n/(10240N)}$.
The expected weighted sum is at most $e^{8\lambda^2/n}$, so the bound
$e^{12\lambda^2/n}$ holds with probability at least
$1-e^{-4\lambda^2/n}$. After the norm and other exceptions there is
still success probability at least $D^{-2}$. These stricter inequalities
allow transfer to the cell.

Sample $D^{C_2 k}$ independent first entries. The miss probability for
one tuple is at most $\exp(-D^{C_2 k-2})$, enough to cover every cell
for $C_2$ large. Conditional on success, choose one good entry per cell
and sample $D^{C_3 k}$ independent copies of $Z_0$. Each needed hit is
missed with probability at most $\exp(-D^{(C_3-C_1)k})$. Choose $C_3$
large and use the same union bound. The two norm bounds and all cross
products hold with probability $1-o(1)$ by Gaussian tails and
$\exp(O(k\ell))=\exp(o(n))$ pairs. Thus fixed lists exist.
\end{proof}

\subsection{Quantiles on a mark}\label{quantiles}
The following argument will also apply with the smaller residual
variance $1/(nb)$ used in \sect{steps}. Let $\mathcal K$ be the admissible
set of slopes at the start of a stage. It lies in the radius-four ball
and has $\mu_b$-mass at least $9/10$. For each point $u$ of a
$D^{-8}$-net of the unit sphere of the mark $U$, take a cap
\[
       \mathcal K\cap\{g:g^\top u\ge q(u)\}
       \quad\text{of mass }p,\qquad q(u)\ge1/(10\sqrt n).
\]
Such quantiles exist by continuity and the Gaussian mass above
$1/(10\sqrt n)$, which is greater than $0.4$ before restricting to
$\mathcal K$. For the zero space take just $\mathcal K$.
Select one direction $v_i$ and hit each cap by a slope $g=r'-v_i$.
Denote the set of hits by $\mathcal B_i$ and its support by
$H_i(Y)=\max_{g\in\mathcal B_i}g^\top Y$. For several marks take their
separate nets and the union of their hits.

Suppose a local test vector $Y$ has
$\|\Pi_U Y\|=d$ and $\|Y-du\|\le2h$ for an appropriate net point
(the zero approximant suffices if $d=0$). Then
\begin{align}
 H_i(Y)&\ge d/(10\sqrt n)-8h, \nonumber\\
 \mu_b\{g\in\mathcal K:g^\top Y>H_i(Y)+20h\}&\le p. \label{qmass}
\end{align}
Indeed, an offending slope must have $g^\top u>q(u)$ if $d>0$.
For $d=0$ there are no offenders. We record
$g^\top Y\le H_i(Y)+20h$ for \emph{every} eligible query, including
ones answered by a public term. These inequalities constrain only
subsequent stages. They always use the full original $\mathcal B_i$.
For any completed history a first violated test bounds the mass lost
to tests by their number times $p$, provided earlier defining constraints
held. Equivalently one can intersect the tests successively, since the
surviving set within a stage is contained in its starting set.

\subsection{A common minimum with only the winners retained}
In one frame of at most $N$ stages put
\begin{equation}\label{local}
 a=\frac1{64\sqrt N},\quad d_i=1-\frac{i}{2N},\qquad
                 \phi_{i,g}(Y)=\frac{d_i}{8}(a+g^\top Y).
\end{equation}
The visible function $\Phi$ in \eqref{template} is the maximum of zero,
all retained scores from earlier stages and the current scores.
At the end of a stage retain just its scores that won an actual answer.
An old winner remains available forever. Dropping the others preserves
the selected value and tie choice at every preceding query as long as
new scores are strictly below the then visible maximum. We verify this
strict comparison below.

In this subsection $b=1$. With $S_i=\sum_{j\le i}v_j$ and $S_0=0$,
use the radius-four ball, the historical inequalities of
\sect{quantiles} and all strips $|g^\top S_j|\le1/8$ for $j<i$
to define $\mathcal K$ at stage $i$. Apply Lemma~\ref{simplelist}
with $S=S_{i-1}$. Inductively $\|S_i\|^2\le5i$ by
\eqref{simplemoment}, so a strip fails with probability at most
$2e^{-n/(1280N)}$. With at most $D^3$ calls and stages, the total loss
from the ball, strips and tests is at most
\[
      e^{-\Omega(n)}+2D^3e^{-n/(1280N)}+D^3p=o(1).
\]
This proves the mass induction and leaves fewer than $D^4$ halfspaces
for each cap. These are measures under a fresh reference law on a
fixed history.

Give each previously retained slope $g$ from stage $j$ weight
proportional to $\exp(\lambda g^\top(S_{i-1}-S_j))$. The sum of these
exponentials grows by a factor at most $e^{16\lambda^2/n}$ at a step,
and each new retained term starts at one. At the end it is at most
$D^3e^{16\lambda^2 N/n}<e^{\lambda/8}$. Therefore, writing $S_{\rm end}$
for the last sum and $g=r'-v_j$ for any retained slope,
\begin{equation}\label{own}
 g^\top S_{\rm end}
 =g^\top S_{j-1}+g^\top v_j+g^\top(S_{\rm end}-S_j)
 \le 1/8+(1/8-3/4)+1/8=-3/8.
\end{equation}
Thus $y_*=4aS_{\rm end}$ has norm at most $\sqrt5/16$ and all retained
scores are negative there. This proves the zero minimum in
\eqref{template}. A slope that was never retained need not obey
\eqref{own}.

\subsection{The block rule and the single-scale bound}\label{block}
Take $P,K_P,M_P$ from \eqref{eq:coarsed}. Choose
\begin{align*}
 k&=\lceil1000 K_P\rceil,\quad
 N=k\lfloor 10^{-12}M_P/k\rfloor,\quad
 T=\lfloor c_0 DP/\ell\rfloor,\\
 \alpha&=10^{-4}/N,\qquad
 \sigma=10^{-6}\alpha\,2^{-P}/\sqrt D,\qquad \Delta=D^{-10}.
\end{align*}
Then $N=\Theta(M_P)$, $N\le cn/\ell$ and $k\ell=o(D)$.
Use $N/k$ blocks of $T$ calls. Start each block with $U=0$ and a new
stage, with indices increasing throughout the frame. A call is eligible
if $\|x\|\le1$ and $G(x)\le2\sigma$. Before replying to it form
\begin{equation}\label{scaleA}
             s=\max\{a,G(x)/\sigma\}.
\end{equation}
If $\dist(y/s,U)>\alpha$, adjoin $y/s$ to $U$ and start a fresh
stage using that span, before giving the reply. Stop before answering
a proposed $k$th addition in any block. Up to a stop there are at most
$k$ stages per block. Ineligible calls leave the mark unchanged.

For an eligible reply, $Y=y$ is within $\alpha s$ of the mark and
$D^{-8}\|y\|\le\alpha a$. Thus \eqref{qmass} applies with $h=\alpha s$.
Write $V$ for the visible maximum before division by two in units of
$\sigma$. If $s>a$ the graph gives $V\ge s$. Otherwise the current
score gives $V\ge s/32$ since $H_i(y)\ge-8\alpha s$. A later score
satisfies
\begin{equation}\label{within}
 \frac{d_j}{8}(a+g^\top y)
 \le\frac{d_j}{d_i}V+\frac{20\alpha s}{8}
 \le\left(1-\frac1{2N}+80\alpha\right)V<V .
\end{equation}
The decrease of the multiplier on the \emph{whole} affine function
pays for the error even for large $s$. At ineligible queries the
graph or radial term dominates since $\Phi(y)\le(a+4\|y\|)/8$.
Thus all actual replies, including repeated points, agree by induction
with the final maximum of retained pieces.

\topic{Counting the winning pairs}
A stop supplies $k$ columns $y/s$ at successive distances above
$\alpha$. Guess the block, the state at its start and the witness
positions, using $m+O(k\ell)$ bits. For every call guess a maximizing
graph row, a winner type, and for an affine winner its stage and the
two public indices. These cost $O(k\ell)$ bits per call.
At the interrupted query the row suffices. Given the nominated rows
the guesses reconstruct the exact replies, hence the queries and
scales by the update maps. For instance an affine winner gives
$\sigma d_i(a+g^\top y)/16$ and $(\sigma d_i g/16,0)$.
The replay never reconstructs the mark, the losing pairs or the
admissible set. For a repeated pair at two stages, the stage index
resolves the different multipliers exactly.

Use Lemma~\ref{row} with $(Y_j,Z_j)=(y,z)/s$, $M_0=1/a$,
$\eta=\alpha$ and $q=T$. Rounding costs $\sqrt n\Delta/a\le\sigma$,
and $120\sqrt D\,\sigma/\alpha\le2^{-P}$. Hence the stop probability
is bounded by
\[
      2^{m+O(k\ell)+O(Tk\ell)-kP(r-T)}=2^{-\Omega(DkP)}.
\]
Indeed $m\le DkP/1000$ and $c_0$ is sufficiently small. Fix a matrix
satisfying the norm bound with no stop, possible by \eqref{goodnorm}. Every tested point, including the output,
has gap at least
\[
 \frac{\sigma a}{64}
   =\frac{10^{-10}2^{-P}}{4096\sqrt D\,N^{3/2}}>4\eps,
\]
since $N\le10^{-12}(2^{-P}Z)^{2/3}$. Counting $TN/k$ calls proves
\eqref{eq:coarsed}.

\section{Orthogonal steps and preservation across scales}\label{steps}
Two costs in the preceding argument prevent its direct iteration.
The sum of exponentials grows too quickly over $\Theta(D)$ stages, and
the constraints from many frames would cumulatively remove too much
Gaussian mass. We shorten the second list entries and move toward the
minimum by orthogonal steps. At a change of scale we dilate the old
constraints. This allows future slopes to grow in old test directions
just as the scores carrying them decrease.

\subsection{Frames, strips and dilation}\label{dilate}
Fix $1\le k\le cn/2$ and take
\begin{equation}\label{frames}
 B_0=\lfloor cn/k\rfloor,\quad N=k B_0,\quad
 M=100,\quad \rho=2^{-12},\quad t_e=\rho^e,\quad
 E=\lfloor R/12\rfloor .
\end{equation}
Frames are indexed by $0\le e<E$, each with $B_0$ blocks. Use
\eqref{local}, restarting the stages at one in each frame.
For $p_0$ polynomially many tapes take $b=\ell+\lceil\log_2p_0\rceil$.
The deterministic case has $p_0=1$ and $b=\ell$. Use $p=2^{-10b}$
and the law $\mu_b$ of \sect{change}. Within each frame we will choose
orthonormal steps $u_i$, one per stage, and set $S_i=\sum_{j\le i}u_j$.

Start frame zero with the radius-four ball. Start each later frame with
\begin{equation}\label{dilation}
      \mathcal K_{e,0}=\{g:\|g\|\le4\}\cap M\mathcal K_{e-1,\rm end}.
\end{equation}
At stage $i$ choose the step and all cap hits using the starting set
$\mathcal K_{e,i-1}$. Keep $\mathcal B_i$ fixed while answering queries.
For each eligible query charge the exceptional mass in \eqref{qmass}
against that same starting set. Form $\mathcal K_{e,i}$ by intersecting
it with the new strip $|g^\top S_i|\le1/8$ and all the stage's test
halfspaces. These constraints apply only to future choices. In fact
the new strip can exclude a current winner, which remains in the loss.
Keep the last strip and all tests in $\mathcal K_{e,\rm end}$ even
when the frame ends early. The sets are closed and convex, and the
older ball constraints are redundant.

\begin{lemma}\label{massB}
Every starting and terminal set, and each intermediate admissible set,
has $\mu_b$-mass at least $9/10$, provided that the steps are orthonormal
and at most $p_0D^3$ tests are recorded, with $p_0=1$ in the deterministic case.
\end{lemma}
\begin{proof}
A closed convex set $\mathcal K$ of such mass contains the radius
$1/(2\sqrt n)$ ball about zero. Otherwise the hyperplane perpendicular
to the segment from an excluded point to its nearest point in the set
would bound the mass by $\Pr\{N(0,1)\le1/2\}<9/10$.
Since $M\mathcal K=\mathcal K+(M-1)\mathcal K$, dilation includes the
$(M-1)/(2\sqrt n)$ neighborhood. For variance at most $2/n$ the
distance to $\mathcal K$ has mean at most
$\pi\sqrt{\ln(10/9)/n}$ and one-sided tails $e^{-nt^2/\pi^2}$
by \sect{change}. Thus the dilated set misses mass less than $10^{-3}$.

For a realized sequence of $j\le N$ steps, take a fresh $g\sim\mu_b$.
The increments $g^\top u_i$ are independent and centered. Split according
to the first crossing of $1/8$ in absolute value. Conditional on each
crossing time and the increments so far, the expected final square is
at least $1/64$. Consequently
\begin{equation}\label{maximal}
 \Pr\left\{\max_{i\le j}|g^\top S_i|>1/8\right\}
 \le64(1+1/b)j/n\le128c .
\end{equation}
The radius-four exception is exponentially small and the tests together
cost at most $p_0D^3p=o(1)$ by \eqref{qmass}. Adding these losses
to the dilation loss proves the induction, including truncated frames.
\end{proof}

\subsection{Orthogonal steps and the energy estimate}\label{energy}
We need one $v_i$ of norm at most two per stage, with all cap hits
of the form $g=r'-v_i$, $\|r'\|\le2/\sqrt b$. Write $\mathcal V_h$
for the directions used $h$ frames ago, one per stage, including
directions without retained scores. Within the current frame define
\[
     J(S)=\sum_{h\ge1}4^{-h}\sum_{v\in\mathcal V_h}(v^\top S)^2 .
\]
Form $P_i$ as the span of earlier $u_j,v_j$ in this frame and
every old $v\in\mathcal V_h$ for which $|v^\top S_{i-1}|\ge2^h$.
For one mark we may also include its whole subspace of dimension
at most $k$. Require
\begin{equation}\label{step}
 u_i=\frac{\Pi_{P_i^\perp}v_i}{\|\Pi_{P_i^\perp}v_i\|},
 \qquad \|\Pi_{P_i^\perp}v_i\|\ge3/4.
\end{equation}
If $J(S_{i-1})\le2N$ then at most $2N$ old directions qualify.
Thus $\dim P_i\le4N+k<n/10$. Once a projection crosses its threshold
it stays fixed, since the next steps are orthogonal to its direction.
The overshoot is at most two. In particular throughout the frame
\begin{equation}\label{freeze}
                |v^\top S_i|\le2^h+2\le2^{h+1}
                  \qquad (v\in\mathcal V_h).
\end{equation}

Put $\lambda=400b$ and $\beta=16\lambda^2/(nb)$. Let $\Psi_i$ sum one
quantity per retained score. Use $\exp(\lambda (r')^\top(S_i-S_j))$
for a score from stage $j\le i$ of this frame and
$\exp(\lambda (r')^\top S_i)$ for an older score. Thus old terms
restart at one. Introduce
\[
       \mathcal E_i=J(S_i)+N2^{-4b} e^{-i\beta}\Psi_i .
\]
At step $i$ we impose
\begin{equation}\label{energyreq}
                    \mathcal E_i^{\rm pre}\le\mathcal E_{i-1}+1 ,
\end{equation}
where the left side precedes insertion of the stage's new retained terms.

\begin{lemma}\label{energyselection}
Suppose the number of retained scores is at most $p_0 D^3\le 2^{3b}$.
With \eqref{step} and \eqref{energyreq}, one has $\mathcal E_i\le2N$
and $\Psi_{\rm end}<e^{\lambda/8}$. For any fixed admissible previous
data with $\mathcal E_{i-1}\le2N$, a draw $V\sim N(0,I/n)$ satisfies
$\|V\|\le2$, \eqref{step} with $4/5$ and \eqref{energyreq} with $1/2$
in place of $1$, jointly with probability at least $2D^{-2}$.
\end{lemma}
\begin{proof}
The initial terms and all insertions together cost at most $N2^{-b}$,
so $\mathcal E_i\le i+N2^{-b}$. It follows that
$\Psi_{\rm end}\le2^{4b+1}e^{N\beta}<e^{\lambda/8}$ since
$N\le10^{-9}n$.

For the selection assertion, the normalized projection of $V$ is uniform
on the sphere in dimension $d=n-\dim P_i$. For a unit uniform $u$ on
this sphere and any vector $w$,
\[
 \EE e^{t w^\top u}\le e^{t^2\|w\|^2/(2d)}.
\]
Indeed the odd moments vanish. Dividing the moments of a Gaussian
coordinate by the independent radial moments gives even moments
$(2j-1)!!/[d(d+2)\cdots(d+2j-2)]$ in a unit direction of the subspace.
Summing the exponential series gives the inequality.
In particular each exponential grows in expectation by at most
$e^\beta$. Since the increment in $S$ is centered,
\[
 \EE J(S_{i-1}+u)-J(S_{i-1})
 \le \frac2n\sum_{h\ge1}4^{-h}4N \le3N/n .
\]
Thus $\EE\mathcal E_i^{\rm pre}\le\mathcal E_{i-1}+3c$.
Markov's inequality leaves probability at least
$(1/2-3c)/(2N+1)$ for the stricter energy bound. The two norm
exceptions cost $e^{-\Omega(n)}$, by $\dim P_i\le4N+k$ and
\sect{change}. This proves the assertion.
\end{proof}

We have only established the probability of the step conditions.
Section~\ref{slices} combines them with \emph{all} required cap hits for a
common first entry. In particular, the residuals $r'$ need satisfy
the energy condition only in subsequent steps, when they are known.

\subsection{The terminal point and exact intercepts}\label{intercept}
At the end of frame $e$ set
\begin{equation}\label{centers}
 y_e^*=4a S_{\rm end},\qquad b_0'=0,\qquad b_{e+1}'=b_e'+t_e y_e^*,
 \qquad Y_e=(y-b_e')/t_e .
\end{equation}
We have $\|y_e^*\|\le1/16$ and $\|b_e'\|\le1/(16(1-\rho))$.
For a retained slope $g=r'-v_j$ in this frame the earlier strip bounds
$g^\top S_{j-1}$ by $1/8$. Moreover
$g^\top u_j\le2/\sqrt b-3/4\le-5/8$ eventually. The subsequent
contribution is at most $1/8$ by orthogonality to $v_j$ and
Lemma~\ref{energyselection}. Hence $g^\top S_{\rm end}\le-3/8$.
For any retained slope of age $h$, \eqref{freeze} and the same
exponential bound give $g^\top S_{\rm end}\le2^{h+1}+1/8$.
At $y=b_E'$ the contribution of a score's own frame to $g^\top Y_e$
is at most $-3a/2$ and that of later frames is bounded by
\[
                 4a\sum_{h\ge1}\rho^h(2^{h+1}+1/8)<a/4 .
\]
Thus the nominal affine score $t_e^2\phi_{i,g}(Y_e)$ is negative there.

A description of the previous centers could be quite long. We round
the intercept in the \emph{definition} of the objective. With
$\omega=2^{-8R}$ replace each nominal score by
\begin{equation}\label{rounded}
 \psi_{e,i,g}(y)=\frac{t_e d_i}{8}g^\top y+\omega I_{e,i,g},
 \qquad
 I_{e,i,g}=\left\lfloor
      \frac{t_e^2 d_i a-t_e d_i g^\top b_e'}{8\omega}
                  \right\rfloor .
\end{equation}
Use these scores from the first call, including in the winner rule.
The loss in a score is in $[0,\omega)$ and the signed integer takes
$O(R)$ bits. The historical tests still use the nominal supports.
Define $\Phi$ as the maximum of zero and the retained $\psi_{e,i,g}$,
temporarily including all current scores while a stage is open.
It is convex, has slopes of norm at most $1/2$, and is at most
$a/8+(\|y\|+1/3)/2$. With \eqref{template} this gives the desired
regularity and a zero minimum at $(b_E',Ab_E')$.

\subsection{Protecting exact replies at all scales}\label{protect}
Use
\begin{equation}\label{precise}
       \Delta=2^{-20R},\quad \sigma=2^{-16R},\quad \eta=2^{-12R}.
\end{equation}
A block starts with $U=\operatorname{span}(b_e')$. As in \sect{block},
start a new stage there. On eligible calls adjoin the raw $y$ precisely
when its distance from $U$ exceeds $\eta$, changing stage before the
reply and stopping at a proposed $k$th addition. The eligibility test
is still $\|x\|\le1$, $G(x)\le2\sigma$. Since $t_e\ge2^{-R}$,
$Y=Y_e$ is within $D^{-8}$ of the mark for its reply. With
$s=1+\|Y\|$ apply \eqref{qmass} to $Y/s$ at $h=D^{-8}$. By homogeneity
we may record
\begin{equation}\label{past}
              g^\top Y\le H_i(Y)+D^{-4}s .
\end{equation}
Indeed $20D^{-8}\le D^{-4}$. The support estimate implies, uniformly
in $Y$,
\[
 L_i=a+H_i(Y)\ge a/2+\|Y\|/(20\sqrt n),\qquad
                    D^{-4}s\le2D^{-3}L_i
\]
for sufficiently large $D$. The decrease of $d_i$ therefore separates
the current nominal maximum $t_e^2 d_i L_i/8$ from every later score of
this frame by at least $1/(4N)$ times that maximum.

For a score of frame $f=e+h$, $h\ge1$, its slope belongs to
$M^{h-j}\mathcal K_{e+j,\rm end}$ for each $0\le j<h$, by
\eqref{dilation}. By \eqref{past} and the final strip in each frame,
\begin{align*}
 g^\top Y&\le M^h(H_i(Y)+D^{-4}s),\\
 |g^\top(b_f'-b_e')/t_e|
 &\le \tfrac a2\sum_{j=0}^{h-1}\rho^j M^{h-j}
       \le\frac{aM^h}{2(1-\rho/M)} .
\end{align*}
In units of $t_e^2/8$, the future nominal score is at most
\begin{align*}
 &(\rho M)^h\left[(\rho/M)^h a+H_i(Y)+D^{-4}s+
                          \frac{a}{2(1-\rho/M)}\right]_+\\
 &\hspace{2.3em}\le(\rho M)^h(1+2D^{-3})L_i<L_i/4 ,
\end{align*}
where $[w]_+=\max\{w,0\}$. The current score in these units is at least
$L_i/2$. This comparison also handles arbitrarily large local vectors.
Rounding costs $\omega=o(t_e^2a/N)$, so in either comparison a gap of
at least a fixed positive constant times $\sigma t_e^2a/N$ remains in
the outer maximum. At ineligible queries the public terms dominate
the hidden ones by at least a constant times $\sigma$.

Deleting unused scores at stage ends now preserves the transcript just
as in \sect{block}. The point at every call has final gap at least
$\sigma t_{E-1}^2a/128>\eps$, since $\eps\le2^{-100R}$. These estimates
also give room for the neighborhood construction of \sect{smooth}.
Only existence of the lists with short indices and exclusion of a stop
remain for the point oracle.

\section{Simultaneous selection and the deterministic bounds}\label{slices}
A direct use of \eqref{hit} for each point of a net would charge
$O(k\ell^2)$ bits for a hit when $b=\ell$. The extra factor $\ell$
on the $k$ term matters for large memory. The cap inequalities all
depend on the same projection. We first discard a small set of bad
fibers of that projection. This serves every cut at once. To keep
the residuals short, we then contract the projected part of each
surviving cap toward its own conditional mean.

\subsection{Simultaneous estimates on the fibers}\label{fibers}
We include the elementary marginal fact used to contract sets of good
fibers.
\begin{lemma}\label{marginal}
Let $K$ be a compact convex subset of a product of Euclidean spaces.
For $c'>0$ the function
$x\mapsto\int {\bf1}_K(x,z)\exp(-c'\|z\|^2)\,\dd z$ is upper
semicontinuous and log-concave, allowing zero values.
\end{lemma}
\begin{proof}
Upper semicontinuity follows by the closed constraint and the integrable
Gaussian majorant. To prove the second assertion integrate one coordinate
at a time. If the current integrand is log-concave, its one-dimensional
sections $f,g$ at two fixed base points and the section $h$ at their
convex combination of weight $\theta\in(0,1)$ satisfy
$h((1-\theta)s+\theta t)\ge f(s)^{1-\theta}g(t)^\theta$.
Only positive integrals $A_f,A_g$ need consideration. Each normalized
section is positive and continuous in the interior of its interval of
positivity by concavity of its logarithm. Let $s(q),t(q)$ be their
inverse distribution functions for $0<q<1$. Their derivatives are
$A_f/f(s(q))$ and $A_g/g(t(q))$. Change variables by the increasing
map $w(q)=(1-\theta)s(q)+\theta t(q)$. Weighted arithmetic--geometric
mean gives
\[
 \int h\ \ge\int_0^1 h(w(q)) w'(q)\,\dd q
       \ge \int_0^1 A_f^{1-\theta}A_g^\theta\,\dd q .
\]
One may first integrate over compact subintervals and then pass to
the limit. Thus each integration preserves log-concavity, proving the
lemma by induction.
\end{proof}

Fix $b=\ell$, $p=2^{-10b}$, a mark $U$ of dimension $j\le k$, and a
closed convex admissible set $\mathcal K$ in the radius-four ball.
Consider \emph{every} cap
\begin{equation}\label{cap}
 \mathcal A=\mathcal K\cap\{g:\Pi_U g\in C_0\},
 \qquad \mu_b(\mathcal A)\ge p/2 ,
\end{equation}
where $C_0$ is a closed halfspace in $U$ or $U$ itself.
For $x\in U$ write
\begin{align*}
 \mathcal K_x&=\{z\in U^\perp:x+z\in\mathcal K\},\qquad
 m(x)=(\mu_b)_\perp(\mathcal K_x),\\
 f_v(x)&=\Pr\{(Z_0)_\perp-v_\perp\in\mathcal K_x,\
                            \|(Z_0)_\perp\|\le3/(2\sqrt b)\}.
\end{align*}
Subscripts $U,\perp$ denote the two projections or Gaussian marginals.
For each $x$ with $m(x)\ge p/16$, \eqref{hit} on $U^\perp$ gives
\[
    \Pr_{V_\perp}\{ f_V(x)<\delta\}\le2^{-50b},\qquad
                          \delta=2^{-C_4 b^2}.
\]
Here we apply \eqref{hit} with mass parameter $p/8$ and $s=50b\ln2$.
Truncation subtracts at most $e^{-\Omega(n)}$ by the Gaussian square
moment, absorbed on increasing $C_4$ since $b^2=o(n)$. Fubini and
Markov imply that, except with probability $16\cdot2^{-50b}/p$,
\begin{equation}\label{fibergood}
 (\mu_b)_U\{x:m(x)\ge p/16,\ f_V(x)<\delta\}\le p/16 .
\end{equation}
This event concerns only $V_\perp$ and does not depend on the cut.

Fix such a $v_\perp$. By Lemma~\ref{marginal} applied to
$x+z-v_\perp\in\mathcal K$, $\|z\|\le3/(2\sqrt b)$, each set
$\{x:f_v(x)\ge\delta\}$ is closed and convex. For a large absolute $C_5$ put
\[
 T=C_0\cap\{x:f_v(x)\ge\delta\}\cap
                 \{x:\|x\|\le C_5\sqrt{(j+b)/n}\}.
\]
This compact convex set has $(\mu_b)_U$-mass at least $p/4$.
Indeed the integral of $m(x)$ over $C_0$ is at least $p/2$. Small
fibers, exceptional fibers and the complement of the ball each cost
at most $p/16$, the last by $\EE\exp(n\|X\|^2/8)\le2^{j/2}$ for
$X\sim(\mu_b)_U$.

\topic{Contraction inside a cap}
Let $\bar x=\EE[X\mid X\in T]$. It belongs to $T$ by convexity and
closedness. Jensen's inequality for the exponential in direction
$\bar x/\|\bar x\|$, when nonzero, gives
$s\|\bar x\|\le s^2/n+\ln(4/p)$ for $s>0$. Optimizing yields
$\|\bar x\|\le2\sqrt{\ln(4/p)/n}$. Set
\[
       d_0=\frac1{100C_5\sqrt b},\qquad
       T'=\bar x+d_0(T-\bar x)\subseteq T .
\]
Impose $\|v_U\|\le\sqrt{j/(nb)}$. Then for $x'\in T'$,
\begin{equation}\label{compact}
 \|x'+v_U\|\le1/(2\sqrt b),\qquad
                 nb\|x'+v_U\|^2=O(j+b^2).
\end{equation}
Indeed multiplying the triangle bound by $\sqrt b$ gives at most
$2\sqrt{b\ln(4/p)/n}+\sqrt{(j+b)/n}/100+\sqrt{j/n}$,
using $j\le cn/2$. The contraction leaves every point in the cap and
keeps its fiber good.

Compare the density of $(Z_0)_U-v_U$ at $x'=\bar x+d_0(x-\bar x)$
to the reference density at $x$. The normalizing factor times the
Jacobian is
$(nb/(2\pi))^{j/2}d_0^j=(100C_5)^{-j}(n/(2\pi))^{j/2}$,
and the reference density is at most $(n/(2\pi))^{j/2}$.
Thus
\[
 \Pr\{(Z_0)_U-v_U\in T'\}
 \ge (100C_5)^{-j}\exp[-O(j+b^2)]\,(\mu_b)_U(T).
\]
The independent perpendicular probability is at least $\delta$
throughout $T'$. The squared norm bounds on both components sum to
less than $4/b$. We have proved simultaneously for all caps in
\eqref{cap} that
\begin{equation}\label{slicedhit}
   \Pr_{Z_0}\{Z_0-v\in\mathcal A,\ \|Z_0\|\le2/\sqrt b\}
                          \ge 2^{-O(k+b^2)} .
\end{equation}
In dimension $j=0$ the projected law is a point mass at zero and
\eqref{fibergood} gives the assertion directly.

\subsection{Finite lists in the full dimension range}\label{listsC}
\begin{prop}\label{longlist}
Fix $b=\ell$, $p=2^{-10b}$ and $1\le k\le cn/2$. There are two public
lists with indices of $O(k\ell+\ell^2)$ bits that work for every tuple
of the following form.
\begin{itemize}
\item There is one mark $U$ of dimension $j\le k$. The common body
$\mathcal K$ is the closed radius-four ball intersected with at most
$D^4-1$ closed halfspaces. There are at most $(4D^8)^k$ caps of the
form \eqref{cap}, each of $\mu_b$-mass at least $p$, all using this
body and mark.
\item The stage data of \sect{energy} satisfy $1\le i\le N\le cn$ and
$\mathcal E_{i-1}\le2N$. The sum $S_{i-1}$ is formed from $i-1$
orthonormal steps. There are at most $N$ old directions of norm at
most two per age $1\le h\le D$, and at most $D^3$ residuals of norm
at most $2/\sqrt b$, each with its accumulated coefficient in $[0,2N]$
in $\mathcal E_{i-1}$. The space $P_i$ contains $U$ and has dimension
at most $4N+k$. All these data, including the coefficients and the
projector onto $P_i$, are fixed before the new draw.
\end{itemize}
For each such tuple a \emph{single} first entry $v_i$ of norm at most
two satisfies \eqref{step} and \eqref{energyreq}. For every cap there
is a second entry $r'$ of norm at most $2/\sqrt b$ with $r'-v_i$ in
that cap. In particular one may use all quantile caps of a stage.
\end{prop}
\begin{proof}
Fix a tuple. For Gaussian $V$, the event
$\|V_U\|\le\sqrt{j/(nb)}$ has probability at least $2^{-O(k\log b)}$
by bounding each of $j$ coordinates by $1/\sqrt{nb}$. Conditional on it,
$V_\perp$ is unchanged. In particular the normalized step in $P_i^\perp$
has the law used in Lemma~\ref{energyselection} and the strict length
test still has exponentially small exception. The upper norm test
follows from the same bound on $V_\perp$ with the small fixed addition
$j/(nb)$ to its squared norm. Subtract the failure probability of
\eqref{fibergood}. We obtain joint probability at least
$D^{-2}2^{-O(k\log b)}$ for all the strict step and energy requirements
and \eqref{slicedhit}. No independence of the energy and
\eqref{fibergood} is needed.

For a uniform choice, use the cells of Lemma~\ref{simplelist}, keeping
an actual representative of the \emph{whole} tuple in each cell.
In each tuple record the common set and the cap halfspaces separately.
Tighten their thresholds in the representative by $D^{-37}$ without
changing their normals. This keeps the cuts in the representative's
actual mark. Each mass remains at least $p/2$ by the slab estimate
there, also for $p=2^{-10\ell}\ge2^{-10}D^{-10}$. There are at most
$D^4$ constraints per cap. Membership transfers to all tuples in that
cell. The common tightened set still satisfies the convexity and radius
requirements of \sect{fibers}.

Record also the projector onto $P_i$, $S_{i-1}$, old directions with
their ages, and each residual vector with its coefficient in
$\mathcal E_{i-1}$. The latter includes the exponential already accumulated
and lies in $[0,2N]$. Use mesh $2^{-100000b}$ on real entries and
retain all discrete sizes and indices. Recording the projector directly
avoids any continuity requirement at a freezing threshold.
If $\|v\|\le2$, the normalized projection varies by
$O(n2^{-100000b})$ on the stricter length event, by the triangle
inequality for normalization. Quadratic expressions have polynomially
bounded variation coefficients. Each old weighted term is multiplied
by $e^{-\beta+\lambda(r')^\top u}$, with $e^{2\lambda}$ bounding the
positive exponential. Even after summing the terms, changes in the
energy comparison are $o(1)$. Thus the strict margins transfer.

The logarithm of the number of cells remains $2^{O(k\ell)}$.
A first list of $2^{C_6 k\ell}$ samples covers every cell with
probability tending to one by the joint probability above. Choose one
successful first entry per representative and discard entries of norm
above two. A second independent list of $2^{C_7(k\ell+\ell^2)}$ samples
misses any prescribed cap with probability at most
\[
                 \exp\{-2^{C_7(k\ell+\ell^2)-O(k+\ell^2)}\}.
\]
Take $C_6,C_7$ sufficiently large for the two union bounds.
Discard entries of norm above $2/\sqrt b$, since \eqref{slicedhit}
already counts only shorter hits. This avoids multiplying a norm
exception by the sizes of these potentially very large lists.
\end{proof}

\subsection{Counting the calls for all memory budgets}\label{count}
Take
\begin{equation}\label{capcost}
 k=\lceil1000(1+m/(DR))\rceil,\qquad
 \Gamma=kR+\ell^2,\qquad
 T=\left\lfloor c_0D\,\frac{kR}{\Gamma}\right\rfloor .
\end{equation}
First suppose $k\le cn/2$. The lists of Proposition~\ref{longlist}
make the construction of \sect{steps} applicable. The costs of a guessed winning pair,
its frame and stage, a graph row and the integer in \eqref{rounded}
sum to $O(k\ell+\ell^2+R)=O(\Gamma)$. No center is needed. As in the
replay of \sect{block}, guess a single block up to the proposed $k$th
addition, its starting state and the witness positions. There are at
most $T$ nominated rows. The raw $y$ columns have successive distances
above $\eta$ even if the center is removed from the span. They have
norm at most one. We have $\sqrt n\Delta\le\sigma$ and
$120\sqrt D\,\sigma/\eta\le2^{-R}$. Lemma~\ref{row} gives an upper
bound on the stop probability of
\begin{equation}\label{stop}
       2^{m+O(k\ell)+O(T\Gamma)-kR(r-T)}
                   =2^{-\Omega(DkR)} .
\end{equation}
Here $m\le DkR/1000$ and $c_0$ is chosen after the list constants.
There is therefore a matrix with the required norm and no stop.
Since $T\to\infty$, $B_0=\Theta(D/k)$ and $E=\Theta(R)$, the number
of calls is
\begin{equation}\label{total}
 E B_0 T=\Theta\!\left(\frac{D^2 R^2}{\Gamma}\right)
        =\Theta\!\left(\frac{D^3 R^2}{m+D(R+\ell^2)}\right).
\end{equation}
All stage and call counts used above are at most $D^3$.

\topic{A direct lower bound without a memory constraint}
Remove the graph from \eqref{template}. Take $N=\lfloor cn\rfloor$
and one call per stage for the same $E$ frames. Before each reply
take the line spanned by the current local $Y_e$ as its mark, or
the zero space. Apply Proposition~\ref{longlist} with $k=1$. The
sphere of a line has two points, so keep all scores, at most $2EN$.
There is no stop and no count of states. The comparisons of
\sect{protect} apply with $G=0$, and $(b_E',0)$ is a common minimizer.
This proves $\Omega(DR)$ with unlimited memory. For $k>cn/2$ in
\eqref{capcost} one has $m=\Omega(D^2R)$, so this term alone suffices.
In the other range the maximum of the two bounds is at least half their
sum. This proves the deterministic point version of \eqref{eq:main}.

\subsection{One function against polynomially many tapes}\label{tapes}
Fix $a_0>0$ and suppose $p_0\le D^{a_0}$ tapes together have
probability strictly greater than $1/3$. We use the
notation $b=\ell+\lceil\log_2 p_0\rceil$,
$p=2^{-10b}$ and $L_b=b(k+b)$. Assume $k\ell=o(D)$, so $L_b=o(D)$.
In \eqref{step} omit the marks from $P_i$. Use the same energy with
this $b$ and the union of the separate nets of $p_0$ marks of dimension
at most $k$. We explain why indices of $O(L_b)$ bits suffice.

Apply \eqref{fibergood} separately to every mark with the new $b,p$.
Require also $\|V_U\|\le C_5\sqrt{(k+b)/n}$ for each mark. The
combined exception is at most
$p_0(16\cdot2^{-50b}/p+2^{-30b})$ after increasing $C_5$. This leaves
probability at least $D^{-2}$ jointly with the stricter step conditions.
In the proof of \eqref{slicedhit} use $T'=T$ for each mark. On it
$nb\|x+v_U\|^2=O(L_b)$ and $\|x+v_U\|\le1/(2\sqrt b)$ because
$L_b=o(n)$. Direct comparison of densities gives a hitting probability
at least $2^{-O(L_b)}$. For the cells use halfspace mesh $2^{-40b}$
and tightening $2^{-37b}$. Even $p_0D^4$ halfspaces per cap have
total slab loss below $p/2$. The energy mesh in \sect{listsC} works
unchanged for $p_0D^3$ terms. With at most $p_0(4D^8)^k$ caps, the
logarithm of the number of cells is $2^{O(k\ell+b)}$. The same two
sampling arguments prove the index assertion. In this range
$L_b=O(k\ell+\ell^2)$.

\topic{Synchronizing the stages}
Give each tape its own block span, initialized at the common center.
Choose one common stage. Run each tape until it finishes the block or
reaches a query requiring an addition. Leave such a query unanswered.
When every tape has paused or finished, keep the winners from all tapes
and close the stage. If there are pending queries, adjoin each to its
own span, select one common next stage and answer them. Repeat.
A tape still paused at the last transition has participated in every
preceding transition of this block. Hence unless some tape attempts
a $k$th addition, there are at most $k$ stages in a block. Record tests
and energy terms over all tapes. This is why the cap counts add, and
why a span of dimension $p_0k$ is unnecessary.

\topic{One block in the first frame}
Take $k\ge3$ and orthogonal unit vectors $w,w'$. In the first block
let one tape start at $x=0$, where a stage-one affine piece wins.
Its next query has $y=3w/4$ and $z=Ay$. This point is eligible since
$\|x\|\le3\sqrt5/8$. The tape pauses until the span includes $w$ and
stage two opens. The public radial score is at least $1/4$ and wins.
Now query the graph at $y=hw$, $h=a/(100N)$. The old affine piece
wins again. Before rounding, its lead over every stage-two piece is
at least $(a/(2N)-8h)/8>\omega$ in hidden units, by the slope bounds.
A graph query with $y=3w'/4$ is pending until the next transition.
Both answered queries of stage two use the full $H_2$ in
\eqref{past}, even if no stage-two piece wins on any tape and all
are discarded. The pending query gets its first test in stage three.
The old winner remains in the completed loss.

Replay only the offending tape, guessing its identity at cost $O(b)$.
All effects of other tapes on its replies are included in the winning
keys and signed integers. Thus \eqref{stop} still holds after adjusting
$c_0$. Every chosen tape fails on the same final loss. In this range
$\Gamma=o(DR)$, so \eqref{total} includes the $DR$ term up to constants.
In particular an initial seed of $O(\log D)$ bits selects only
polynomially many complete tapes. The support condition concerns
whole tapes, regardless of how many positions a run inspects.

\subsection{The quadratic barrier at polynomial accuracy}\label{polynomial}
We prove the extension with $(2+\nu)\log_2D\le L\le100D$. If
$L\ge100\ell$ it follows already. For $L<100\ell$, set
\begin{align*}
 P_0&=\left\lfloor L\min\{1/100,\nu/(10(2+\nu))\}\right\rfloor,
 & k&=\lceil1000(1+m/(DP_0))\rceil,\\
 E&=\lfloor P_0/12\rfloor,\qquad \alpha=10^{-4}/N,
 & \sigma&=10^{-6}\alpha\,2^{-P_0}/\sqrt D,\\
 \Delta&=2^{-50(P_0+\ell)},\qquad \omega=2^{-20(P_0+\ell)},
 & \Gamma&=k(P_0+\ell)+\ell^2,\\
 T&=\lfloor c_0 DkP_0/\Gamma\rfloor .
\end{align*}
For $k\le cn/2$ take $B_0,N,M,\rho,t_e$ from \eqref{frames}.
In the graph-free construction, used in particular when $k>cn/2$,
reset $N=\lfloor cn\rfloor$ before computing $a$ and $\alpha$.
Keep $M,\rho,t_e$ and the displayed $E$, with one call per stage.
Here $P_0=\Theta_\nu(L)$, $P_0\le\ell$ and $t_e\ge2^{-P_0}$.

In the graph construction keep the eligibility test. For each eligible
query take
\begin{equation}\label{scales}
          s=\max\{a,G(x)/(\sigma t_e^2)\}.
\end{equation}
Adjoin $y/(t_e s)$ precisely when its distance from the span containing
$b_e'$ exceeds $\alpha$. Thus $Y_e$ is within $\alpha s$ of the
resulting mark. Since $\|Y_e\|\le2^{P_0+1}\le4D$,
$D^{-8}\|Y_e\|\le\alpha a$. Apply \eqref{qmass} with $h=\alpha s$
and record $g^\top Y_e\le H_i(Y_e)+20\alpha s$.
In particular $H_i(Y_e)\ge-8\alpha s$.

Let $V$ be the visible nominal maximum in units of $\sigma t_e^2$
before division by two, using the actual retained set. The graph for
$s>a$ and the current score otherwise give $V\ge s/32$. Also
$V\ge d_i L_i/8$ with $L_i=a+H_i(Y_e)$. Later scores of this frame
obey \eqref{within} in these units. The dilation calculation of
\sect{protect} bounds later frames by
\[
  (\rho M)^h[L_i+20\alpha s]_+/8
         \le(\rho M)^h(2+80\alpha)V<V/4 .
\]
The rounded maximum loses at most $\omega/t_e^2=o(a/N)$ in these
units, leaving a margin of $\Omega(\sigma t_e^2a/N)$.
The terminal-point argument is unchanged.

At a stop the normalized raw columns have norm at most $1/(t_e a)$,
successive distances above $\alpha$ and graph error at most
$\sigma t_e\le\sigma$. Rounding costs $\sqrt n\Delta/(t_e a)\le\sigma$.
The maximizing unshifted row at each call recovers $s$ exactly.
Since $120\sqrt D\,\sigma/\alpha\le2^{-P_0}$, the exponent in \eqref{stop}
is now $m+O(k\ell)+O(T\Gamma)-kP_0(r-T)=-\Omega(DkP_0)$.
The proof with several tapes uses \sect{tapes} in the stated range.
Without the graph set $s=a$, take $\operatorname{span}(Y_e)$ as
the mark (the zero space if $Y_e=0$), and keep all hits as in
\sect{count}. The $EN$ calls give $\Omega_\nu(DL)$ independently
of memory.
Every output gap is at least a fixed positive constant times
\[
       \sigma t_{E-1}^2 a \ \ge\ c'\,2^{-3P_0} D^{-2}
                            \ \gg\ \eps ,
\]
since $3P_0\le3(L-2\log_2D)/10$. For $k\le cn/2$, counting as in
\eqref{total} gives the second term with $L$ in place of $R$.
For $k>cn/2$ we have $m=\Omega_\nu(D^2L)$, so the graph-free
bound suffices. In particular at
$\eps=D^{-2-\nu}$, for all deterministic budgets,
\begin{equation}\label{polyresult}
             Q=\Omega_\nu\!\left(D\ell+
                    \frac{D^3\ell^2}{m+D\ell^2}\right).
\end{equation}

\section{Exact neighborhoods and smooth strictly convex losses}\label{smooth}
At the origin, the restriction of $\|z-Ay\|_\infty$ to any ball
determines all the rows, for one can test near each coordinate axis
of the $z$ space. A pointwise bound on the information in a single
winner is therefore insufficient for a local oracle. Small independent
offsets make a large collection of nearly tied pieces unlikely, even
when queries are adaptive. For the deterministic and short-tape proofs we first give
exact restrictions on radius-$u$ balls for a nonsmooth objective, then map these restrictions
to radius-$u/2$ balls for a smooth objective.

\subsection{Close objects in the deterministic construction}\label{close}
In \sect{count} or \sect{polynomial} write $P=R$ or $P=P_0$,
respectively, and use the corresponding $\Gamma$. Let
\begin{equation}\label{localcost}
 q=\lfloor c_2 DkP/\Gamma\rfloor,\qquad
       T=\lfloor c_0 DkP/\Gamma\rfloor,\qquad u=2^{-C_8\Gamma}
\end{equation}
with $c_2<1/16$ small, then $c_0$ small enough that $T\le q/2$,
then $C_8$ a sufficiently large even integer. In particular $q\to\infty$.
Independently of the matrix, sample offsets uniform on the $1/u$
equally spaced grid points of $[0,\sqrt u)$ starting at zero.
Before the outer division by two make the following changes.
\begin{itemize}
\item Replace each row score by $|z_j-A_jy|-U_j$. Both signs share one
offset and constitute one object.
\item For each possible affine key subtract $U_{\rm key}$ from
$\sigma\psi_{e,i,g}$. Its key consists of the frame, stage, two public
indices and signed integer in \eqref{rounded}. Use a single copy per
key. The finite table is sampled before any stage selection.
\end{itemize}
The offsets of distinct objects are independent. Zero and the radial
term are unchanged. Continue using the unshifted $G$ for eligibility
and for \eqref{scales}.

At the center of a query, call an object close if its shifted score is within
$4u$ of the visible maximum, including the public terms. On the norm
event every object before division is $2$-Lipschitz. Thus only close
objects and the public terms are needed on the entire ball of radius
$u$. Retain \emph{every} close affine score at stage end. Keep recording
only the one nominal historical inequality per eligible center. The
margins of \sect{protect} and \sect{polynomial} apply to the nominal scores irrespective
of which objects were retained. Indeed for a sufficiently large $C_8$,
\begin{equation}\label{tiny}
             \sqrt u+4u=o(\sigma t_{E-1}^2 a/N).
\end{equation}
For the parameters of \sect{count} use $t_{E-1}\ge2^{-R}$, $N\le D$, $R\ge\ell$.
For \sect{polynomial} use $t_{E-1}\ge2^{-P_0}$ and
$\Gamma\ge P_0+\ell$. Thus no omitted future score can affect any
old restriction. Deleting a nonclose score also cannot affect one.
More explicitly, a maximizer at any point of an earlier ball was
close at its center while visible, so was kept at the end of its
stage. At the terminal point the unshifted value was zero, and the
unchanged zero term keeps it zero.

\topic{First appearances}
In addition to the $k$th addition, stop when a block first sees $q$
distinct close objects. Truncate the last list at $q$ in a fixed order
if needed. Before a stop there are at most $E B_0 q\le D^3$ retained
affine scores on one tape, within the energy allowance. For several
tapes use a separate stop count for each tape and retain the union
of all close scores. The allowance is then $p_0D^3$.

Guess one offending tape if necessary, the time, the block, its
starting state and witness positions. Guess at most $q$ first appearances
\emph{within the block}, specifying for each its call and row or affine
key. Include one maximizing unshifted row per call to recover the
scale when needed. There are at most $q+T$ named matrix rows.
The entire description costs at most
\begin{equation}\label{locbits}
       m+O(k\ell+b)+O(q\Gamma+T\ell)\le DkP/8
\end{equation}
bits for the indicated choice of constants. To replay a call add its
new objects to all previously seen objects of this block and take the
maximum with zero and the radial term throughout the ball. All
previously seen objects are still present, and all currently relevant
ones are included for a correct schedule. Thus the next query is
determined without naming subsets of previously seen objects. On a
stop call only the center is needed.

For a fixed guess, reveal the named matrix rows but defer each offset
until first appearance. The center of the call is determined before
the fresh offsets of that call. Every new object after the first new
one at that call must have shifted score within $4u$ of the first.
Its conditional probability of doing so is at most
\[
                     8\sqrt u+u\le2^{-C_8\Gamma/3}.
\]
Here the scores before shifts are determined by the guesses, including
the integer in each key. The selection of the key may have depended
on offsets in the true run. In this calculation it is a fixed guess.
In a schedule reaching $q$ there are at least $q-T\ge q/2$ such tests.
Successive conditioning multiplies their bounds, enough to sum over
\eqref{locbits} since $q\Gamma=\Theta(c_2DkP)$.

For a schedule with fewer objects that stops at the $k$th addition,
expose its named rows and offsets. The corresponding columns pass
the same volume tests as before. Lemma~\ref{row} yields the additional
factor $2^{-kP(r-q-T)}$, which pays for \eqref{locbits}. These two
bounds also handle coincident stops by counting a truncated schedule
first when necessary. On the required norm event the two implications
from actual stops to successful guesses hold. The estimates for the
guesses themselves used independent unrestricted rows and offsets.
There is thus a common completed loss with no stop and output gap
bounded below by a constant times $\sigma t_{E-1}^2a$.

In the unlimited-memory construction of \sect{count} every current
score is kept and there is no graph. The strict margins themselves
give the local result without offsets. One may always use the smaller
radius in \eqref{localcost} with the original value of $k$ from the
memory budget. This includes the case treated without the graph in
\sect{polynomial}.

\subsection{Smoothing without loss of information}\label{convolution}
We use the local smoothing principle and radial perturbation of Peng
and Wu~\cite[\S9.4]{PW}. In their parallel setting a proximal step
precedes convolution. Here a ball average suffices once the partial
and completed losses agree throughout the query neighborhood.
For a completed loss $F_U$ hard at radius $u$, average over the
ball of radius $u/12$, then convolve with a radial smooth probability
density supported on that ball.
For instance, normalize $\exp(-1/(1-144\|x\|^2/u^2))$ inside the ball
and extend by zero. Each derivative at the boundary vanishes because
exponential decay dominates every power. Finally average the two
translates by $\pm(u/3)e$, where $e$ is the first $z$ coordinate
vector. The last symmetric average is useful for the exact examples
in Appendix~\ref{ledger}. Denote the result by $P$.

The averaging has total support radius $u/2$, so $P$ is nonnegative,
convex, $1$-Lipschitz and uniformly within $u/2$ of $F_U$. It is
$C^\infty$ by differentiating the compactly supported smooth kernel.
Its gradient has Lipschitz constant at most $12D/u$. Indeed convolve
first by the smooth density. By the divergence theorem the gradient
of the subsequent ball average equals $12D/u$ times the spherical
average of the boundary value times the outward unit normal. Translating
the center changes each boundary value by at most the translation
length. The final symmetric average preserves the bound.

Use
\begin{equation}\label{smoothformula}
 h(x)=\sqrt{1+\|x\|^2}-1,\qquad
            \widehat F(x)=\frac{P(x)+100u h(x)}{1+100u}.
\end{equation}
The tangential and radial Hessian eigenvalues of $h$ are
$(1+\|x\|^2)^{-1/2}$ and $(1+\|x\|^2)^{-3/2}$. Its gradient has norm
at most one and $h$ is coercive. Hence $\widehat F$ is strictly convex,
has a unique global minimum, is globally $1$-Lipschitz and has gradient
Lipschitz constant at most $13D/u$. In all cases $\|x_*\|\le\sqrt5/6$
at the previous zero. If $\|x\|\ge1/2$ then
$h(x)-h(x_*)\ge\sqrt{5/4}-\sqrt{41/36}>1/20$.
Since $P(x_*)\le u/2$, the new minimizer has norm less than $1/2$.
For an output excluded by our lower bounds, with old gap $g$, the new gap is at least
\[
                        \frac{g-101u}{1+100u}>\eps
\]
by \eqref{tiny} for the deterministic constructions. For the randomized
constructions apply this inequality to every old gap above $2\eps$,
using $u=o(\eps)$ in \eqref{ucommon}. On failure of the
norm event in the fixed distribution, apply \eqref{smoothformula} to the zero substitute,
giving $100u h/(1+100u)$. This uses the same transformation on every
input, without requiring a test for norm failure.

The restriction of $F_U$ on the radius-$u$ ball determines every value
of $\widehat F$ on the concentric radius-$u/2$ ball. Thus a smooth
local algorithm induces a nonsmooth local algorithm with the same
persistent state and call count. The temporary map may compute this
transformation exactly. At $\epsD$ with $m=O(D\ell^2)$, \eqref{ucommon} gives a gradient
Lipschitz bound polynomial in $1/\epsD$, with the exponent depending
on the memory constant.

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
Sections~\ref{count}--\ref{polynomial} give the deterministic and
short-tape bounds. At $Q=O(DL)$ the second term forces
$m=\Omega_\nu(D^2L)$, and Proposition~\ref{upperbound} supplies the
matching algorithm. The close-object count in \sect{close} and the
local transformation above give the same lower bounds at radius $u/2$,
with $u$ from \eqref{localcost}.
\end{proof}

\noindent
Together with \sect{survive}, the transfer proves the smooth claims
of Theorems~\ref{th:threshold} and~\ref{th:rand}.

\section*{Remaining questions}
The threshold determines how much state is needed to attain the
optimal query order. It leaves open the query cost of working with
less state. A concrete case of the question of Woodworth and
Srebro~\cite[\S4, Question~2]{WS} is whether, at
$\epsD=\exp(-(\ln D)^2)$, some fixed constants $C$ and $a$ suffice
for $CD\ell^2$ bits and $D^a$ calls. Even for deterministic
algorithms the lower bound here at this budget is only quadratic in
$D$ up to logarithms.

\appendix
\titleformat{\section}{\Large\bfseries\color{ink}}{Appendix~\thesection}{0.65em}{}
\section{Finite examples and their scope}\label{ledger}
The proofs are analytic. The accompanying \texttt{verify.py}
uses rational arithmetic and sign comparisons involving square roots
to illustrate some issues that arise in simulations.

\topic{Interpolation versus a fixed oracle}
A finite transcript $(x_i,f_i,g_i)$ with $\|g_i\|\le1$ and
$f_j\ge f_i+g_i^\top(x_j-x_i)$ for every ordered pair is interpolated
by the maximum of the supporting planes. A proposed minimum can be
included with slope zero. These tests alone cannot check which
subgradient the prescribed oracle returns. In the completed
\texttt{QuantileGame} examples take $y=0$, $z_0=z_1=1/4$ and all
other coordinates zero, numbering rows from zero. Both graph rows
give $1/8$ and both positive slopes support the loss. The code
accepts row one for interpolation and rejects it when comparing
with the completed tie rule, which selects row zero.

\topic{Adaptive rounding and releases}
For dimensions three and five, \texttt{check\_stream\_rounding}
enumerates the free signs at each coarsening of two adaptive
streams and uses rational matrix inversion to check the trace
bound, the direction of error and a spectral bound on prefixes.
It does not implement the cutting-plane method.
The function \texttt{check\_disclosures} groups a three-coordinate
grid by histories of maxima and close coordinates. It reconstructs
each group from strict interval tests for unreleased coordinates,
including histories with ties. The test uses distances without
the common frame offset. The omission and line comparisons in
\texttt{check\_sampling\_and\_crossing} use small row sets and
selected rational parameters and residual lengths in \sect{high}.
They do not optimize the quotient walls or certify the adaptive
probability estimates.

\topic{The role of losing scores}
The quantile examples use a finite uniform law in place of the
Gaussian. When the code restores discarded candidates, some later
values change. The construction uses the entire support for recording
a historical test but retains only winners for point queries.
The \texttt{OrthogonalGame} examples check translated frames,
dilation, and recovery of a winning score from its integer intercept.
Changing that integer by one unit in the reconstruction is detected
by comparison with the completed value. Planar fibers illustrate
the contraction of \sect{fibers}. The four-tape example uses a
shared basis, whereas \sect{tapes} maintains separate spans.

\topic{Other variants}
The program also checks finite paths of branching algorithms,
row exposures, Gram determinants, shifted neighborhoods and several
older support functions. These include quadratic penalties and
grouped constraints that differ from the quotient in \sect{high}.
In the smooth examples a single affine piece wins on each translated
kernel ball. Its average equals the value at the translated center
by symmetry. These checks do not establish the general convolution
claim. The program counts ordered pairs of points in interpolation tests, so
one example can dominate the total. The mixed shifted-object
example alone accounts for $4^5\cdot37^2$ pairs, about $59\%$.
The orthogonal constructions account for about $6\%$ and the
earlier walls for $5\%$. The separate controls and additional checks
above are excluded. Neither that count nor any finite search proves
existence of the public lists or a bound for all algorithms.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript preparation and editing.

\clearpage
\pdfbookmark[1]{References}{refs}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{3.5pt}
\raggedright
\bibitem{BSS}
Joshua Batson, Daniel A. Spielman, and Nikhil Srivastava.
\href{https://doi.org/10.1137/090772873}{Twice-Ramanujan sparsifiers}.
\emph{SIAM Journal on Computing} 41(6), pp.~1704--1721, 2012.
\href{https://arxiv.org/abs/0808.0163}{arXiv:0808.0163}.

\bibitem{B}
Mo\"ise Blanchard.
\href{https://doi.org/10.1109/FOCS61266.2024.00141}{Gradient descent is Pareto-optimal in the oracle complexity and memory tradeoff for feasibility problems}.
In \emph{65th IEEE Symposium on Foundations of Computer Science},
pp.~2413--2435, 2024.

\bibitem{BZJlow}
Mo\"ise Blanchard, Junhui Zhang, and Patrick Jaillet.
\href{https://doi.org/10.1287/moor.2023.0208}{Quadratic memory is necessary for optimal query complexity in convex optimization: Center of mass is Pareto optimal}.
\emph{Mathematics of Operations Research} 50(4), pp.~2941--2971, 2025.
\href{https://arxiv.org/abs/2302.04963}{arXiv:2302.04963}.

\bibitem{BZJup}
Mo\"ise Blanchard, Junhui Zhang, and Patrick Jaillet.
\href{https://proceedings.neurips.cc/paper_files/paper/2023/hash/1395b425d06a50e42fafe91cf04f3a98-Abstract-Conference.html}{Memory-constrained algorithms for convex optimization}.
\emph{Advances in Neural Information Processing Systems} 36,
pp.~6156--6189, 2023.
\href{https://arxiv.org/abs/2306.10096}{arXiv:2306.10096}.

\bibitem{BGP}
G\'abor Braun, Crist\'obal Guzm\'an, and Sebastian Pokutta.
\href{https://doi.org/10.1109/TIT.2017.2701343}{Lower bounds on the oracle complexity of nonsmooth convex optimization via information theory}.
\emph{IEEE Transactions on Information Theory} 63(7), pp.~4709--4724, 2017.
\href{https://arxiv.org/abs/1407.5144}{arXiv:1407.5144}.

\bibitem{BJLLS}
S\'ebastien Bubeck, Qijia Jiang, Yin Tat Lee, Yuanzhi Li, and Aaron Sidford.
\href{https://proceedings.neurips.cc/paper_files/paper/2019/hash/3c0cd9bcd0686e8bc0a9047eae120cc5-Abstract.html}{Complexity of highly parallel non-smooth convex optimization}.
\emph{Advances in Neural Information Processing Systems} 32,
pp.~13900--13909, 2019.

\bibitem{CP}
Xi Chen and Binghui Peng.
\href{https://doi.org/10.1109/FOCS57990.2023.00086}{Memory-query tradeoffs for randomized convex optimization}.
In \emph{64th IEEE Symposium on Foundations of Computer Science},
pp.~1400--1413, 2023.
\href{https://arxiv.org/abs/2306.12534}{arXiv:2306.12534}.

\bibitem{MSSV}
Annie Marsden, Vatsal Sharan, Aaron Sidford, and Gregory Valiant.
\href{https://proceedings.mlr.press/v178/marsden22a.html}{Efficient convex optimization requires superlinear memory}.
In \emph{35th Conference on Learning Theory}, PMLR 178,
pp.~2390--2430, 2022.

\bibitem{MNS}
Michael Menart, Aleksandar Nikolov, and Ohad Shamir.
Stronger memory-query tradeoffs for convex optimization: The limitations
of subquadratic memory.
\href{https://arxiv.org/abs/2607.24827}{arXiv:2607.24827}, 2026.

\bibitem{NY}
A.~S. Nemirovski and D.~B. Yudin.
\href{https://www2.isye.gatech.edu/~nemirovs/Nemirovskii_Yudin_1983.pdf}{\emph{Problem Complexity and Method Efficiency in Optimization}}.
Translated by E.~R. Dawson. Wiley, 1983.

\bibitem{OG}
Mark Obozov and Alexander Gasnikov.
Optimal oracle complexity across all dimensions with quadratic work per iteration.
\href{https://arxiv.org/abs/2612.37288}{arXiv:2612.37288}, 2026.

\bibitem{PTW}
Rina Panigrahy, Kunal Talwar, and Udi Wieder.
\href{https://doi.org/10.1109/FOCS.2010.82}{Lower bounds on near neighbor search via metric expansion}.
In \emph{51st IEEE Symposium on Foundations of Computer Science},
pp.~805--814, 2010.

\bibitem{PW}
Qian Peng and Peiwei Wu.
\emph{The Query Depth of Parallel Convex Minimization on the Euclidean Ball}.
Zenodo, 22 December 2026.
\href{https://doi.org/10.5281/zenodo.25518502}{doi:10.5281/zenodo.25518502}.

\bibitem{Vaidya}
Pravin M. Vaidya.
\href{https://doi.org/10.1007/BF02592216}{A new algorithm for minimizing convex functions over convex sets}.
\emph{Mathematical Programming} 73(3), pp.~291--341, 1996.

\bibitem{WS}
Blake Woodworth and Nathan Srebro.
\href{https://proceedings.mlr.press/v99/woodworth19a.html}{Open problem: The oracle complexity of convex optimization with limited memory}.
In \emph{32nd Conference on Learning Theory}, PMLR 99,
pp.~3202--3210, 2019.

\bibitem{YB}
Jialin Yu and Mo\"ise Blanchard.
Exponential memory/query-complexity tradeoffs in high-accuracy
feasibility problems.
\href{https://arxiv.org/abs/2611.29320}{arXiv:2611.29320}, 2026.

\end{thebibliography}
\end{document}